\documentclass[11pt,reqno,letterpaper]{amsart}

\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{xcolor}
\definecolor{paperlink}{RGB}{0,0,114}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=paperlink,citecolor=paperlink,urlcolor=paperlink,
  pdftitle={Every bi-Perron number has a power that is a pseudo-Anosov stretch factor}}
\allowdisplaybreaks

\newtheorem{thm}{Theorem}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{res}{Theorem}[section]
\newtheorem{prop}[res]{Proposition}
\newtheorem{lem}[res]{Lemma}
\theoremstyle{definition}
\newtheorem{defn}[res]{Definition}
\theoremstyle{remark}
\newtheorem{rem}[res]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\ex}{e_x}
\newcommand{\ey}{e_y}
\newcommand{\lean}[1]{\texttt{#1}}
\numberwithin{equation}{section}
\newcommand{\outside}{\emph{(Not formalized.)}}
\newcolumntype{P}[1]{>{\raggedright\arraybackslash}p{#1}}
\begin{document}

\title[Fried's conjecture on pseudo-Anosov stretch factors]{Every bi-Perron number has a power that is a pseudo-Anosov stretch factor}

\author[]{Brandon Barker}
\urladdr{https://brandonbarker.me/proofs/}


\begin{abstract}
Fried asked in 1985 whether every algebraic unit $\beta>1$ whose Galois conjugates lie in the closed annulus $\beta^{-1}\le|z|\le\beta$, with at most one on each boundary circle, has a power that is the stretch factor of a pseudo-Anosov homeomorphism. We answer affirmatively. For every such $\lambda$ we construct an orientation-preserving pseudo-Anosov homeomorphism, with orientable invariant foliations, of a closed connected orientable surface of genus at least $2$, whose stretch factor is $\lambda$, or $\lambda^2$ when $-\lambda^{-1}$ is conjugate to $\lambda$. The surface is glued from parallelograms arranged in a cyclic pattern of cylinders, and the homeomorphism re-cuts a few of these cylinders and then shifts the pattern by one step. The number of crossings between cylinders is prescribed by a $2\times2$ matrix of Laurent polynomials with nonnegative coefficients, chosen so that an eigenvalue equation holds exactly at the given number. We also determine the stretch factors obtainable, up to powers, from Penner's construction: a bi-Perron number has a power that is the stretch factor of a map arising from that construction if and only if none of its conjugates lies on the unit circle. As consequences, every real number field is the trace field $\mathbb{Q}(\alpha+\alpha^{-1})$ of some stretch factor $\alpha$, and there are stretch factors of algebraic degree $6$ that are not the spectral radius of any nonnegative integral aperiodic matrix of size at most $N$, for arbitrarily large $N$. The surfaces depend on the number and we give no bound on their genus. The main results have been formalized in Lean.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{The question}
A pseudo-Anosov homeomorphism of a surface preserves two transverse measured foliations. It stretches the leaves of one by a factor $\lambda>1$ and contracts those of the other by the same factor \cite{Th88}. The number $\lambda$, called the \emph{stretch factor}, dilatation or expansion constant, governs the growth of lengths of curves under iteration, and $\log\lambda$ is the topological entropy of the map. Stretch factors are algebraic integers of a restricted kind, and it is natural to ask which algebraic integers occur.

Following Liechti and Pankau \cite[\S1]{LP}, a \emph{bi-Perron number} is a real algebraic unit $\lambda>1$ such that every Galois conjugate $\lambda'$ of $\lambda$, other than $\lambda$ itself and possibly one of $\pm\lambda^{-1}$, satisfies $\lambda^{-1}<|\lambda'|<\lambda$. Fried proved that the stretch factor of every pseudo-Anosov homeomorphism is a bi-Perron number \cite[Theorem~1]{Fr85}, \cite[\S3.2]{LP}, and asked \cite[Problem~2, pp.~543--544]{Fr85}:

\begin{quote}
Suppose $\beta$ is an algebraic unit, $\beta>1$, all algebraic conjugates of $\beta$ lie in the annulus $A(\beta)=\{|z|\in[\beta^{-1},\beta]\}$ and at most one lies on either boundary. Is there a power $\beta^p$, $p=1,2,\dots$ that is the expansion constant of a pseudo-Anosov homeomorphism? An affirmative answer would solve the problem of which $\lambda$'s arise as growth rates of surface homeomorphisms.
\end{quote}

An affirmative answer became a folklore conjecture \cite[\S1]{St17b}; see also \cite[\S1]{LP}, \cite[\S1]{DS}, \cite[Question~10.3]{Ma}. Lanneau and Liechti call the question ``a major challenge in the theory'' \cite[\S1]{LL}. It is described as open in \cite[\S2.1]{Ra} and \cite[\S1]{HLW} and as ``still a deep problem'' in \cite[\S4.3]{RZ}.

\subsection{Main results}
We say that a real number $x$ is \emph{realized} if there are a closed connected orientable surface $S$ of genus at least $2$ and an orientation-preserving pseudo-Anosov homeomorphism $f$ of $S$ whose invariant foliations are orientable and whose stretch factor is $x$. The precise definitions are in Section~\ref{sec:defs}.

\begin{thm}\label{thm:main}
Let $\lambda$ be a bi-Perron number. Put $\mu=\lambda$ if $-\lambda^{-1}$ is not conjugate to $\lambda$, and $\mu=\lambda^2$ otherwise. Then $\mu$ is realized: it is the stretch factor of an orientation-preserving pseudo-Anosov homeomorphism, with orientable invariant foliations, of a closed connected orientable surface of genus at least $2$.
\end{thm}

\begin{cor}\label{cor:fried}
For every bi-Perron number $\lambda$ there is an integer $k\ge1$ such that $\lambda^k$ is realized.
\end{cor}

\begin{cor}[Answer to Fried's Problem 2]\label{cor:fried2}
Let $\beta>1$ be an algebraic unit such that every conjugate $z$ of $\beta$ satisfies $\beta^{-1}\le|z|\le\beta$, at most one conjugate has $|z|=\beta$ and at most one has $|z|=\beta^{-1}$. Then there is an integer $p\ge1$ such that $\beta^p$ is realized.
\end{cor}

\begin{cor}\label{cor:field}
For every number field $\mathbb{K}\subset\R$ there is a realized number $\alpha$ with $\Q(\alpha+\alpha^{-1})=\mathbb{K}$.
\end{cor}

In all four statements the surface depends on the number. The field $\Q(\alpha+\alpha^{-1})$ is called the trace field \cite[\S1]{St17a}, \cite[\S1]{LL}. Calta and Smillie remarked that it was not known which fields occur as trace fields of surfaces whose Veech groups contain pseudo-Anosov automorphisms \cite[\S1]{CSm}. For totally real fields Corollary~\ref{cor:field} is due to Pankau \cite[Theorem~B]{Pa}.

Fried's closing sentence rests on his reduction \cite[Lemma~2]{Fr85}: a number $\lambda>1$ is the growth rate of a homeomorphism of a compact surface if and only if some power $\lambda^p$ is the expansion constant of a pseudo-Anosov homeomorphism of a connected surface. Combined with this reduction and with \cite[Theorem~1]{Fr85}, Corollary~\ref{cor:fried2} determines the growth rates greater than $1$. \outside\ Neither Fried's reduction nor his necessary condition is part of the formal proof.

\subsection{Penner's construction and further consequences}\label{sec:introP}
In Penner's construction \cite[Theorem~3.1]{Pe88} one takes two multicurves $A$ and $B$ on a surface that intersect minimally and whose union fills the surface. Every product of positive Dehn twists about the curves of $A$ and negative Dehn twists about the curves of $B$ in which every curve occurs is, up to isotopy, pseudo-Anosov. Shin and Strenner proved that the stretch factor of such a map has no conjugate on the unit circle $S^1$ \cite[Proposition~2.3, Corollary~2.5]{SS}, and wrote: ``We do not know whether there are other obstructions'' \cite[\S1]{SS}. They also asked for precise constraints on the location of the conjugates of such stretch factors \cite[\S3]{SS}. Their question there whether these conjugates are dense in $\C$ was answered affirmatively by Strenner \cite[Theorem~1.1]{St17b}.

\begin{thm}\label{thm:penner}
Let $\lambda$ be a bi-Perron number.
\begin{enumerate}
\item No conjugate of $\lambda$ lies on $S^1$ if and only if there are an integer $k\ge1$, a closed connected orientable surface $S$ and a pseudo-Anosov homeomorphism $f$ of $S$ with stretch factor $\lambda^k$ that arises from Penner's construction.
\item If no conjugate of $\lambda$ lies on $S^1$, there are a closed connected orientable surface $S$ of genus at least $2$, an integer $m\ge1$ and a pseudo-Anosov homeomorphism $f$ of $S$ with stretch factor $\mu$, defined as in Theorem~\ref{thm:main}, such that $f^m$ arises from Penner's construction.
\end{enumerate}
\end{thm}

Thus, for stretch factors, up to taking powers and with the surface free to vary, the obstruction of Shin and Strenner is the only one. The implication in (1) from realization to the absence of conjugates on $S^1$ is their result, which we prove again. The precise meaning of arising from Penner's construction is given in Definition~\ref{def:penner}.

\begin{cor}\label{cor:saf}
Let $\mathbb{K}\subset\R$ be a number field of degree at least $3$. There are a closed connected orientable surface $S$, a translation structure on $S$ glued from parallelograms, and a homeomorphism of $S$ that is affine for this structure with derivative $\pm\diag(\alpha,\alpha^{-1})$ for some $\alpha>1$, such that $\Q(\alpha)=\Q(\alpha+\alpha^{-1})=\mathbb{K}$ and both coordinate foliations have vanishing Sah--Arnoux--Fathi invariant, computed from this decomposition into parallelograms.
\end{cor}

The equality $\Q(\alpha)=\Q(\alpha+\alpha^{-1})$ characterizes vanishing of the Sah--Arnoux--Fathi invariant of a pseudo-Anosov map, by a criterion of Calta and Schmidt \cite{CSc} as stated in \cite[Lemma~2.1]{St18}; compare \cite[Theorem~1]{DS}. Examples were constructed in \cite{CSc,DS}, and every lift of a pseudo-Anosov map of a nonorientable surface has this property \cite[Theorem~1.1]{St18}.

The Perron--Frobenius degree of a Perron number $\alpha$ is the least size of a nonnegative integral aperiodic matrix with spectral radius $\alpha$ \cite[\S1]{Ya}. Yazdi constructed bi-Perron numbers of degree at most $6$ with arbitrarily large Perron--Frobenius degree \cite[Corollary~1.3]{Ya} and asked whether there are pseudo-Anosov stretch factors of constant algebraic degree and arbitrarily large Perron--Frobenius degree \cite[Question~4.2(1)]{Ya}.

\begin{cor}\label{cor:pf}
For every integer $N\ge0$ there is a real number $\alpha$ of degree $6$ over $\Q$ that is the stretch factor of a pseudo-Anosov homeomorphism of a closed connected orientable surface and is not the spectral radius of any nonnegative integral aperiodic matrix of size at most $N$.
\end{cor}

Every stretch factor is the spectral radius of some such matrix \cite[p.~543]{Fr85}, \cite[\S4]{Ya}, so Corollary~\ref{cor:pf} answers the first sentence of Yazdi's question. \outside\ The existence of some such matrix is not part of the formal proof. The numbers used in the proof come from a subfamily of Yazdi's construction. An earlier version of \cite{Ya} claimed a result of this kind \cite{Ya17}; the claim was withdrawn in later versions.

\subsection{Earlier results}
Pankau realized a power of every Salem number \cite[Theorem~A]{Pa} and, in his thesis, of every bi-Perron $\lambda$ for which $\lambda+\lambda^{-1}$ is totally real \cite[Theorem~A]{Pa18}. Liechti and Pankau did the same whenever all conjugates lie in $\R\cup S^1$ \cite[Theorem~1]{LP}. These results use Thurston's construction \cite{Th88}, a product of two multitwists of the same sign. As Veech showed, its stretch factors have totally real trace field \cite[\S1, Theorem~2.5]{Pa}, \cite[Theorem~1]{LP}. They assert that some power is realized. Pankau asked whether $\lambda$ itself is a stretch factor for the numbers covered by his theorem \cite[Question~5.2]{Pa18}; Theorem~\ref{thm:main} gives this when $-\lambda^{-1}$ is not conjugate to $\lambda$. Stretch factors having both a conjugate on $S^1$ and a conjugate outside $\R\cup S^1$ exist \cite[\S1]{Ve}, \cite[Theorem~6.6]{DL}. They lie outside the reach of both Thurston's and Penner's constructions, and we know of no earlier general realization theorem covering them. Kenyon claimed a proof in degree $3$ and later withdrew it \cite{Ke}.

Other realization results concern special families. Fried himself realized the largest roots of the polynomials $1-(4+t^a+t^{-a})t^b+t^{2b}$ for $b>|a|$ \cite[p.~544]{Fr85}. Baik, Rafiqi and Wu realize leading eigenvalues of certain matrices \cite[Theorem~4]{BRW16}. Rafiqi realizes the largest roots of one family of reciprocal polynomials by specializing Teichm\"uller polynomials \cite[Proposition~1]{Ra}. Do and Schmidt place the minimal polynomial of every bi-Perron unit inside the characteristic polynomial on homology of a pseudo-Anosov map, without controlling the stretch factor \cite[Theorem~4, Remark~5]{DS}. The possible degrees of trace fields in given genus are studied in \cite[Theorem~1.3]{St17a} and \cite[Theorem~2]{LL}. For matrices alone, Thurston characterizes the expansion constants of bipositive integral matrices \cite[Theorems~11.4, 11.9]{Th14} and Ackermann realizes a power of every Perron unit by an integral symplectic matrix \cite[Theorem~11]{Ac}. Hillen, Loving and Wu show that every weak Perron number is the stretch factor of an end-periodic homeomorphism of an infinite-type surface \cite{HLW}.

Rafiqi announces further work on arithmetic structures among surface homeomorphisms \cite[\S4.5]{Ra}, Malestein, Pankau and Tao have given talks on the density of Penner--Thurston pseudo-Anosov mapping classes \cite{Tao}, and Pankau's curriculum vitae of 2024 lists a joint project of the same authors on a new construction of pseudo-Anosov maps. We have seen no text of these works.

\subsection{Outline of the proof}
The construction behind Theorem~\ref{thm:main} has a geometric half and an algebraic half, joined by one eigenvalue equation.

\emph{Geometry (Sections~\ref{sec:data}--\ref{sec:recut}).} Fix $x>1$ and an integer $m$. We glue a surface from parallelograms arranged in rows and columns, each row and each column closing up into a cylinder. The cylinders are indexed by a type in $\{1,2\}$ and a \emph{deck} $q\in\Z/4m\Z$. A column of type $j$ at deck $q$ crosses a row of type $i$ at deck $q+l$ in $n_{ijl}$ parallelograms. Record these counts in the matrix $M_{ij}(x)=\sum_l n_{ijl}x^l$ and put $M^*(x)=M(x^{-1})^T$. Suppose that every shift satisfies $|l|<m$ and that some positive vector $p$ satisfies
\begin{equation}\label{eq:main}
M(x)p=M^*(x)p=(x^m+x^{-m})\,p.
\end{equation}
Then the sides of the parallelograms can be chosen from the right and left eigenvectors of the block matrix $\bigl(\begin{smallmatrix}0&M(x)\\M^*(x)&0\end{smallmatrix}\bigr)$ so that the following map exists. Re-cut a few columns and then a few rows of the same flat surface, each time changing the side that crosses the cylinder by plus or minus its circumference, as a Dehn twist changes homology. Afterwards the parallelogram one deck higher has the shape of the original one scaled by $\diag(x^{-1},x)$. Composing with a shift back by one deck gives an affine homeomorphism with derivative $\diag(x,x^{-1})$.

The restriction on Thurston's construction disappears because $M(x)M^*(x)$ need not be symmetric for $x>1$ and because $M$ is evaluated at a different point for each conjugate.

\emph{Algebra (Sections~\ref{sec:roots}--\ref{sec:descent}).} For fixed $p$, equation~\eqref{eq:main} is linear in the counts $n_{ijl}$. One crossing contributes the pair $(x^lp_je_i,\ x^{-l}p_ie_j)$ and nothing else. We solve the equation exactly for $x=\mu$ and a prescribed $p$ whose entries are Laurent polynomials with integer coefficients in $\xi$, where $\xi$ is the inclusion of the set of conjugates of $\mu$ and their inverses into $\C$. Large shifts of both signs decouple the values at a root $\theta$ and at $\theta^{-1}$ when $|\theta|\ne1$. An eigenvector whose entries cancel at all secondary roots then admits strictly positive real coefficients. At roots on the unit circle the coefficients depend on phases, and we control them uniformly over the compact torus of all phases. Rounding to integers leaves an error, which is removed down a ladder of scales and closed in a fixed bounded piece of a lattice.

\emph{Penner's construction (Sections~\ref{sec:penner}--\ref{sec:conv}).} The existence direction of Theorem~\ref{thm:penner} follows the same plan on a surface with a cyclic symmetry of order $m$, with twist counts in place of crossing counts. Each curve of $B$ crosses at most two curves of $A$, and the equation to be solved is $\sum_c n_c\,c(x^{-1})\,(c(x)\cdot p)=(x^m+x^{-m}-2)\,p$, where $c(x)$ records the crossings of the curve $c$. Here every term carries a diagonal contribution, all delays are positive, and no root lies on the unit circle. The other direction rests on the Hermitian form of Shin and Strenner and on Fathi's identification of the stretch factor with the spectral radius of a product of integer matrices \cite[Th\'eor\`eme~5.4]{Fa}.

The algebraic scheme was first developed for Theorem~\ref{thm:penner} and then adapted to Theorem~\ref{thm:main}. The two proofs are independent of each other in their present form.

\subsection{Related methods}
Fried posed the problem and developed the theory of cross sections and entropy in a fibred cone \cite{Fr79,Fr82}. For maps with oriented foliations he already obtained the stretch factors of other cross sections from twisted homology on an abelian cover \cite[Theorem~2, Propositions~2--4]{Fr85} and used this to produce examples \cite[\S\S5--6]{Fr85}, in \S6 from products of transvections on blown-up tori. He also showed that $(\log\lambda)^{-1}$ extends to a concave function on the cone \cite[Proposition~8]{Fr85} and described flow equivalence through quotients of an abelian cover \cite[pp.~561--562]{Fr85}. Thurston introduced the norm on the homology of 3-manifolds \cite{Th86} (cited secondhand, through \cite{Fr79}, which draws on an earlier version), the multitwist construction \cite[Theorem~7]{Th88} and the bipositive matrix analogue \cite{Th14}. Leininger \cite[\S5.1]{Le} and Pankau \cite[\S\S2--3]{Pa} give the flat-surface form of the construction used here. McMullen introduced Teichm\"uller polynomials and analyzed their dominant root \cite[Appendix~A]{Mc00}. Sun \cite[\S6]{Su}, Hironaka \cite[\S\S3.2--3.4]{Hi12} and Billet and Liechti \cite{BiL} computed stretch factors across a cone from multitwist data, Sun using Laurent polynomial intersection matrices, including a product of such a matrix with its transpose at $t^{-1}$. Hironaka's families, which generalize an example of Penner, compose a map of bounded support with a shift on cyclic quotients of an infinite cyclic cover \cite[\S\S1.3, 1.7]{Hi12}. Rafiqi realized a family of stretch factors by specializing Teichm\"uller polynomials in a fibred cone; his family comes from the case of one row of the equation for Penner's construction displayed above \cite[Proposition~1 and \S4.4]{Ra}.

Penner composed twists with a rotation to obtain a map whose square arises from his construction \cite[\S3]{Pe88}. Liechti and Strenner described the Arnoux--Yoccoz maps in this way \cite{LS20} and computed dilatations of such maps on cycles of curves \cite{LS21}. In dimension one, Thurston realizes a large power $\lambda^N$ and recovers $\lambda$ by placing the map on a cycle of $N$ pieces \cite[\S\S4--5]{Th14}.

The strategy of prescribing an eigenvector is Lind's \cite{Li}; see \cite[Theorem~2.1, Remark~2.3]{Ya}, \cite[Theorem~2.4]{RZ}. Using the dominance of a large power of $\mu$ over its conjugates to obtain positivity appears in \cite[proof of Proposition~7]{LP}. Boyle and Lind express a vector shifted by a large power as a nonnegative integral combination of fixed generators and absorb a bounded remainder \cite[proofs of Theorems~5.1 and~7.2]{BL}. Thurston rounds a real combination and absorbs the remainder in a reserve \cite[Lemma~11.6]{Th14}. In these works the generators can be chosen freely or are translates of one vector. Here they are dictated by the geometry and couple each conjugate with its inverse.

\subsection{Formalization and organization}\label{sec:formal}
Theorems~\ref{thm:main} and~\ref{thm:penner} and Corollaries~\ref{cor:fried}--\ref{cor:field}, \ref{cor:saf} and~\ref{cor:pf} have been proved in Lean~4 with Mathlib, in two formalizations \cite{RepoF,RepoP}. The formal proofs assume no result from the literature and use only the standard axioms of Lean. Known results on which they rely, among them the obstruction of Shin and Strenner, Fathi's theorem, a variant of Yazdi's lower bound and one direction of the criterion of Calta and Schmidt, are proved again in Lean. Pseudo-Anosov maps are formalized as affine automorphisms of flat surfaces; Section~\ref{sec:fol} compares this with Fried's definition.

The proofs in Sections~\ref{sec:data}--\ref{sec:end} follow the formal argument closely. Sections~\ref{sec:penner}--\ref{sec:further} give the argument for Theorem~\ref{thm:penner} and its consequences in outline, with more detail for the new parts. Appendix~\ref{sec:app} matches the statements of this paper with the Lean declarations. Mathematical statements in the text that lie outside the formal proofs are marked \outside\ or appear in remarks so labelled. The account of earlier work in this introduction and in Section~\ref{sec:variants} rests on the cited literature. The results, the formalizations and this text were produced by AI systems, as described in the statement on the use of AI before the references. For works listed with an arXiv version, section, theorem, question and page numbers refer to that version.

Section~\ref{sec:compare} compares the formal statements with Fried's wording and Section~\ref{sec:defs} gives the definitions. Sections~\ref{sec:data}--\ref{sec:descent} prove Theorem~\ref{thm:main}, and Section~\ref{sec:end} assembles the proof and proves Corollary~\ref{cor:field}. Sections~\ref{sec:penner}--\ref{sec:conv} prove Theorem~\ref{thm:penner}, Section~\ref{sec:further} proves Corollaries~\ref{cor:saf} and~\ref{cor:pf}, and Section~\ref{sec:limits} states the limits of the results.

\section{Comparison with Fried's wording}\label{sec:compare}

\subsection{Clause by clause}
Table~\ref{tab:compare} compares each clause of Problem~2 and of Fried's surrounding definitions \cite[pp.~542--544]{Fr85} with the formal statement. ``Stronger'' means that the formal statement asserts more than Fried asks: every witness it provides is acceptable under Fried's wording.

\begin{table}[htbp]
\caption{Fried's wording and the formal statement.}\label{tab:compare}
\centering\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}P{0.14\textwidth}P{0.25\textwidth}P{0.36\textwidth}P{0.18\textwidth}@{}}
\toprule
Clause & Fried's words & Formal statement & Relation \\
\midrule
Unit & ``$\beta$ is an algebraic unit''; on p.~543, ``$\lambda$ and $\lambda^{-1}$ are algebraic integers'' & $\beta$ and $\beta^{-1}$ are integral over $\Z$. & Exact \\
\addlinespace[2pt]
Size & ``$\beta>1$'' & $\beta$ is real and $1<\beta$. & Exact \\
\addlinespace[2pt]
Conjugates & ``all algebraic conjugates of $\beta$'' & All complex roots of the minimal polynomial of $\beta$ over $\Q$, including $\beta$ itself. & Exact \\
\addlinespace[2pt]
Closed annulus & ``lie in the annulus $A(\beta)=\{|z|\in[\beta^{-1},\beta]\}$'' & Corollary~\ref{cor:fried2}: every conjugate satisfies $\beta^{-1}\le|z|\le\beta$. Definition~\ref{def:biperron}: other conjugates equal $\pm\beta^{-1}$ or satisfy $\beta^{-1}<|z|<\beta$. & Exact in Corollary~\ref{cor:fried2}; equivalent in Definition~\ref{def:biperron} \\
\addlinespace[2pt]
Boundary clause & ``at most one lies on either boundary'' & Corollary~\ref{cor:fried2}: at most one conjugate with $|z|=\beta$ and at most one with $|z|=\beta^{-1}$. Definition~\ref{def:biperron}: only $\beta$ on the outer circle and only $\pm\beta^{-1}$ on the inner, at most one of them. & Exact in Corollary~\ref{cor:fried2}; equivalent in Definition~\ref{def:biperron} (Lemma~\ref{lem:equiv}) \\
\addlinespace[2pt]
Power & ``a power $\beta^p$, $p=1,2,\dots$'' & There is a natural number $p\ge1$. Theorem~\ref{thm:main} gives $p\in\{1,2\}$. & Exact in Corollaries~\ref{cor:fried} and~\ref{cor:fried2}; stronger in Theorem~\ref{thm:main} \\
\addlinespace[2pt]
Expansion constant & ``the expansion constant''; the transverse measures scale by $\lambda^{\pm1}$ & The stretch factor $x>1$ in the derivative $\pm\diag(x,x^{-1})$, which scales the transverse measures $|dx|$ and $|dy|$ by $x^{\pm1}$. & Equivalent (Section~\ref{sec:fol}) \\
\addlinespace[2pt]
Pseudo-Anosov map & Two transverse measured foliations preserved by $h$, with measures scaled by $\lambda^{\pm1}$ and prong singularities of order $k\ge3$ & An affine homeomorphism of a flat structure with derivative $\pm\diag(x,x^{-1})$, whose horizontal and vertical leaves are the two foliations. Cone points have $k\ge2$ prongs; $k=2$ is a removable marked point. & Equivalent for orientation-preserving maps; standard, not formalized (Section~\ref{sec:fol}) \\
\addlinespace[2pt]
Surface & ``a compact surface $\Sigma$'', possibly with boundary; tori included & A closed connected orientable surface of genus at least $2$. & Stronger \\
\addlinespace[2pt]
Orientation & No restriction on the orientation of the map or of the foliations & The map preserves orientation and both foliations are orientable. & Stronger \\
\addlinespace[2pt]
Choice of surface & ``a pseudo-Anosov homeomorphism'', with no fixed surface & The surface is quantified existentially inside the universal quantifier over $\beta$, so it may depend on $\beta$. & Exact \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Equivalence of the hypotheses}

\begin{lem}\label{lem:equiv}
A real number $\lambda$ is bi-Perron if and only if it satisfies Fried's condition: $\lambda>1$, $\lambda$ and $\lambda^{-1}$ are algebraic integers, every conjugate $z$ satisfies $\lambda^{-1}\le|z|\le\lambda$, and at most one conjugate lies on each of the circles $|z|=\lambda$ and $|z|=\lambda^{-1}$.
\end{lem}

\begin{proof}
Suppose $\lambda$ satisfies Fried's condition. Since $\lambda$ itself lies on the outer circle, every other conjugate has modulus less than $\lambda$. If a conjugate $z$ on the inner circle were non-real, its complex conjugate would be a second conjugate there. So $z$ is real, hence $z=\pm\lambda^{-1}$, and at most one of the two occurs.

Conversely, let $\lambda$ be bi-Perron. All conjugates lie in the closed annulus and only $\lambda$ lies on the outer circle. It remains to see that $\lambda^{-1}$ and $-\lambda^{-1}$ are not both conjugates. If they were, then because $-\lambda^{-1}$ is a conjugate the set of conjugates would be closed under $z\mapsto-z^{-1}$; applied to $\lambda^{-1}$ this would make $-\lambda$ a conjugate, which is impossible.
\end{proof}

\subsection{Foliations and flat structures}\label{sec:fol}
Fried's definition \cite[p.~542]{Fr85} asks for transverse measured foliations $F_1,F_2$ preserved by $h$ whose transverse measures scale by $\lambda^{\pm1}$, with singularities modelled on the pullback of horizontal lines under $z^{k/2}$ for $k\ge3$. The formal definition asks for an affine automorphism of a half-translation structure. The horizontal and vertical lines of the charts, measured by $|dy|$ and $|dx|$, are the two foliations, and the cone point model is the same map $w\mapsto w^{k/2}$, up to a fixed linear change of coordinates. A cone point with $k=2$ has angle $2\pi$ and is a regular point of both foliations. That an affine map with hyperbolic derivative is pseudo-Anosov is classical \cite[p.~430]{Th88}, \cite[Theorem~3.1]{Le}, and the affine definition is in current use \cite[\S2.1]{DLLP}. In the direction needed here, from an affine map to foliations, the passage between the two definitions is immediate. \outside

\subsection{Variants in later literature}\label{sec:variants}
Later authors state the problem in several forms.
\begin{itemize}
\item \emph{The same class.} Liechti and Pankau \cite[\S1]{LP} use the definition adopted here and ask for a power. Rafiqi and Zeytin \cite[\S4.3]{RZ} also allow either sign of $\lambda^{-1}$; they describe the converse problem without mentioning powers.
\item \emph{Only $+\lambda^{-1}$ excepted.} Strenner \cite[\S1]{St17b}, Margalit \cite[Question~10.3]{Ma} and Kenyon \cite[\S1]{Ke} ask for a power in this narrower class. Margalit writes ``algebraic integer'' but calls these numbers bi-Perron units. Farb and Margalit \cite[\S14.2.1]{FM}, Yazdi \cite[\S1]{Ya} and Farber \cite[\S1]{Far} state it without powers, as does the stronger conjecture recorded in \cite[footnote~1]{Ke} and attributed there through McMullen to Thurston. For the algebraic units in this class Theorem~\ref{thm:main} realizes $\lambda$ itself, so it gives the form without powers.
\item \emph{A closed inner boundary.} Rafiqi \cite[\S2.1]{Ra} and Rafiqi and Zeytin \cite[\S1]{RZ24} use a closed annulus and keep Fried's boundary clause. Do and Schmidt \cite[\S1]{DS}, Baik, Rafiqi and Wu \cite{BRW16,BRW19} and Baik, Choi and Kim \cite[\S1]{BCK} use a closed inner boundary without it. When $\lambda$ is required to be an algebraic unit and the other conjugates to have modulus strictly less than $\lambda$, the class coincides with ours, because a Perron number cannot have a non-real conjugate of modulus $\lambda^{-1}$. The definitions in \cite{BRW16} and \cite[Definition~1.2]{BCK} speak of algebraic integers without requiring a unit, and the latter also omits strict dominance. Read literally they are wider than Fried's class and admit numbers such as $2+\sqrt2$, no power of which is a unit. \outside The definition in \cite{BRW19} is worded like that of \cite{BCK}, but the question there concerns units.
\item \emph{Without powers.} Many statements ask that every bi-Perron number itself be a stretch factor \cite{DS,BRW19,BCK,Ra,RZ24,Mc14}; some give no definition \cite[\S1]{HLW}, \cite[\S1]{LL}. Liechti and Pankau \cite[footnote~1]{LP} and Margalit \cite{Ma} note the distinction.
\end{itemize}

The stronger form without powers stays open for the full class, precisely when $-\lambda^{-1}$ is conjugate to $\lambda$. For orientation-preserving maps squaring cannot be avoided in that case. On the cover where the foliations are orientable, $\varepsilon\lambda$ and $\varepsilon\lambda^{-1}$ are eigenvalues on homology with the same sign $\varepsilon$, and every other eigenvalue has modulus strictly between $\lambda^{-1}$ and $\lambda$ \cite[Lemma~4.3]{BB}, \cite[Theorem~5.3]{Mc03}, \cite[Remark~4 and \S2.2]{DLLP}, \cite[proof of Proposition~2.3]{St18}. The golden ratio, for instance, is the stretch factor of an orientation-reversing Anosov map of the torus \cite[Example~6]{LP}. \outside

\section{Definitions}\label{sec:defs}

This section records the notions on which the main statements rest, in the form used by the formalization.

\begin{defn}\label{def:biperron}
A complex number $z$ is a \emph{conjugate} of a real algebraic number $\lambda$ if it is a root of the minimal polynomial of $\lambda$ over $\Q$. A \emph{bi-Perron number} is a real $\lambda>1$ such that $\lambda$ and $\lambda^{-1}$ are algebraic integers and every conjugate $z\ne\lambda$ equals $\lambda^{-1}$ or $-\lambda^{-1}$ or satisfies $\lambda^{-1}<|z|<\lambda$. For such $\lambda$ put $\mu(\lambda)=\lambda^2$ if $-\lambda^{-1}$ is a conjugate and $\mu(\lambda)=\lambda$ otherwise. The \emph{trace field} of $\lambda$ is $\Q(\lambda+\lambda^{-1})$.
\end{defn}

\begin{defn}\label{def:surface}
A \emph{surface} is a compact, connected, Hausdorff, second countable space locally homeomorphic to the plane, together with an atlas covering all but finitely many points whose transition maps preserve orientation. A continuous injective map of plane domains \emph{preserves orientation} at a point if it sends some small circle about the point to a loop that winds once counterclockwise about the image. A homeomorphism $f$ of a surface \emph{preserves orientation} if, read in charts of the atlas, it preserves orientation at some point.
\end{defn}

On a connected surface one point decides, and an orientation of the complement of finitely many points extends uniquely. \outside

\begin{defn}\label{def:genus}
A surface $S$ has \emph{genus at least $2$} if there are four continuous maps $\varphi_1,\dots,\varphi_4\colon S\to\R/\Z$ and four loops $\gamma_1,\dots,\gamma_4$ in $S$ such that the $4\times4$ integer matrix of winding numbers of the loops $\varphi_a\circ\gamma_b$ has nonzero determinant.
\end{defn}

This exhibits four independent classes in $H^1(S;\Z)$, and a closed orientable surface of genus $g$ has first Betti number $2g$. \outside

\begin{defn}\label{def:flat}
A \emph{flat structure} on a surface $S$ consists of a finite set $\Sigma\subset S$ and an atlas on $S\setminus\Sigma$ whose transition maps are locally $v\mapsto\pm v+c$ and which agrees with the orientation of $S$ at some point. Each point of $\Sigma$ is a \emph{cone point} with $k\ge2$ prongs: in some topological chart $w$ centered at the point, the flat coordinates are locally $\pm L(w^{k/2})+c$ for a local branch of $w^{k/2}$ and a fixed linear map $L$ of positive determinant. The structure is a \emph{translation structure} if all transition maps are translations.
\end{defn}

\begin{defn}\label{def:pa}
A homeomorphism $f$ of $S$ is \emph{affine} for a flat structure with derivative $A$ if at every point $s$ with $s\notin\Sigma$ and $f(s)\notin\Sigma$ the map $f$, read in flat charts, is locally $v\mapsto\pm Av+c$. It is \emph{pseudo-Anosov with orientable foliations and stretch factor $x$} if $x>1$ and $f$ is affine with derivative $\diag(x,x^{-1})$ for some translation structure on $S$.
\end{defn}

\begin{defn}\label{def:realizes}
A real number $x$ is \emph{realized} if there are a surface $S$ of genus at least $2$ and an orientation-preserving homeomorphism $f$ of $S$ that is pseudo-Anosov with orientable foliations and stretch factor $x$.
\end{defn}

The maps we build have derivative $+\diag(x,x^{-1})$ in every chart, so they preserve the orientation of each foliation.

\section{Data and the topological surface}\label{sec:data}

\subsection{Data}

\begin{defn}\label{def:datum}
A \emph{datum} consists of a finite set $\cD\subset\Z$ of \emph{shifts} containing $0$ and $1$, and integers $n_{ijl}\ge2$ for $i,j\in\{1,2\}$ and $l\in\cD$. Put $n_{ijl}=0$ for $l\notin\cD$. For $x\ne0$ define the $2\times2$ matrices
\[
M_{ij}(x)=\sum_{l\in\cD}n_{ijl}x^l,\qquad M^*(x)=M(x^{-1})^T,\qquad H(x)=M(x)M^*(x).
\]
The datum \emph{lies below} an integer $m$ if $|l|<m$ for all $l\in\cD$; then $m\ge2$. Put $\kappa=x^m+x^{-m}$. A vector $p\in\R^2$ \emph{solves} the datum at $(x,m)$ if $M(x)p=M^*(x)p=\kappa p$, that is,
\[
\sum_{j,l}n_{ijl}x^lp_j=\kappa p_i\quad\text{and}\quad\sum_{i,l}n_{ijl}x^{-l}p_i=\kappa p_j.
\]
\end{defn}

The geometric half of the proof establishes the following.

\begin{res}\label{thm:direct}
Let a datum lie below $m$, let $x>1$, and let $p\in\R^2$ have positive entries and solve the datum at $(x,m)$. Then $x$ is realized.
\end{res}

The proof occupies the rest of this section and Sections~\ref{sec:shapes} and~\ref{sec:recut}. Fix such a datum, $m$, $x$ and $p$.

\subsection{Gluings}

\begin{defn}\label{def:gluing}
A \emph{gluing} consists of a finite nonempty set of \emph{cells}, each assigned to a \emph{row} and a \emph{column}, and two permutations of the cells, $\mathrm{right}$ and $\mathrm{up}$, whose cycles are exactly the rows and exactly the columns. Every row and every column contains a cell, and the cells are connected under the two permutations. The space of the gluing is obtained from one copy of $[0,1]^2$ per cell by identifying $(1,t)$ in cell $c$ with $(0,t)$ in $\mathrm{right}(c)$ and $(s,1)$ in $c$ with $(s,0)$ in $\mathrm{up}(c)$.
\end{defn}

\begin{lem}\label{lem:realize}
The space of a gluing is a surface in the sense of Definition~\ref{def:surface}, oriented by the coordinates in the cells. A permutation of the cells commuting with $\mathrm{right}$ and $\mathrm{up}$ induces a homeomorphism that is the identity in cell coordinates.
\end{lem}

\begin{proof}
The space is a quotient of finitely many compact squares, hence compact, and it is connected. It is Hausdorff and second countable because it embeds continuously into a product of circles and intervals, using the cell coordinates modulo $1$ together with finitely many tent functions supported near the vertices, edge midpoints and cell centers. The oriented atlas consists of charts on cell interiors and charts straddling each edge; its transitions are translations. Around each vertex the corners of the incident cells form one finite cycle, and the union of the adjacent quarter cells is parametrized in polar coordinates by a disc. The induced homeomorphism is defined cellwise.
\end{proof}

\subsection{The cyclic gluing}

\begin{prop}\label{prop:cover}
There is a gluing with rows $a_{i,r}$ and columns $b_{j,q}$ for $i,j\in\{1,2\}$ and $r,q\in\Z/4m\Z$, whose cells are indexed by $(i,j,l,c,q)$ with $l\in\cD$, $1\le c\le n_{ijl}$ and $q\in\Z/4m\Z$, the cell lying in row $a_{i,q+l}$ and column $b_{j,q}$. Its surface $S$ has genus at least $2$, and the shift $q\mapsto q+1$ induces a homeomorphism $\tau$ of $S$.
\end{prop}

\begin{proof}
Along each row arrange the cells in increasing lexicographic order of $(l,j,c)$, and along each column in increasing lexicographic order of $(i,l,c)$, both read cyclically. Every row and column is nonempty because $0\in\cD$.

For connectedness, the column $b_{1,q}$ meets $a_{1,q}$ and $a_{2,q}$ through the shift $0$ and meets $a_{1,q+1}$ through the shift $1$. So all rows lie in one component, and every cell lies in a row. The shift $q\mapsto q+1$ permutes rows and columns and preserves the orders, so it commutes with both permutations and induces $\tau$ by Lemma~\ref{lem:realize}.

For the genus, attach to each row or column its \emph{core curve}, running once around through the midpoints of its cells, and its \emph{dual map} $S\to\R/\Z$, which equals the transverse cell coordinate inside that row or column and $0$ outside. The dual map is continuous because $0=1$ in $\R/\Z$. The core curve of a row winds around the dual map of a column once for each shared cell, and symmetrically. The core curve of a row has winding number $0$ under the dual map of any row, since its transverse coordinate is constant; likewise for columns.

Take the rows $a_{1,0},a_{1,2m}$ and the columns $b_{1,0},b_{1,2m}$. Let $u\ge2$ be the number of cells shared by $a_{1,0}$ and $b_{1,0}$; the same number is shared by $a_{1,2m}$ and $b_{1,2m}$. The pairs $a_{1,2m},b_{1,0}$ and $a_{1,0},b_{1,2m}$ share no cell, because a shift congruent to $2m$ modulo $4m$ would have absolute value at least $2m$. With the dual maps of $b_{1,0},b_{1,2m},a_{1,0},a_{1,2m}$ and the core curves of $a_{1,0},a_{1,2m},b_{1,0},b_{1,2m}$, the winding matrix is $\diag(u,u,u,u)$.
\end{proof}

\subsection{Shapes}

\begin{defn}\label{def:shape}
A \emph{shape} $\sigma$ on a gluing assigns a vector $\ex(b)\in\R^2$ to each column $b$ and a vector $\ey(a)\in\R^2$ to each row $a$. A cell in row $a$ and column $b$ is regarded as the parallelogram with bottom side $\ex(b)$ and left side $\ey(a)$: the point $(s,t)\in[0,1]^2$ has flat coordinates $s\,\ex(b)+t\,\ey(a)$. The shape is \emph{valid} if $\det(\ex(b),\ey(a))>0$ for every cell. The \emph{circumference} $V_a$ of a row is the sum of $\ex$ over its cells, and the circumference $V_b$ of a column is the sum of $\ey$ over its cells.
\end{defn}

Here $\det(u,v)=u_1v_2-u_2v_1$. Two cells adjacent in a row share their vertical side $\ey(a)$, and two cells adjacent in a column share $\ex(b)$, so sides glued together have equal vectors.

\begin{lem}\label{lem:flat}
A valid shape $\sigma$ on a gluing determines a translation structure on its surface whose cone points are the vertices and whose charts restrict on each cell interior to a translate of the flat coordinates. If a homeomorphism $f$ is locally of the form $v\mapsto Av+c$ in flat coordinates wherever a point and its image lie in cell interiors, then $f$ is affine with derivative $A$.
\end{lem}

\begin{proof}
Transport the charts of Lemma~\ref{lem:realize} to flat coordinates. Across an edge the two adjacent parallelograms are laid side by side along their common side. Transitions between such charts are translations. Around a vertex, develop the cycle of corners in the plane. The direction of each outgoing edge is the direction of the incoming edge of the next corner, so after one full cycle the accumulated angle $T>0$ is an integer multiple $2\pi N$ of a full turn. Parametrizing a small disc about the vertex so that the flat development is a rotated and scaled copy of $w\mapsto w^N$ exhibits a cone point with $k=2N\ge2$ prongs.

For the second claim we use the following fact: a continuous function on an open subset of the plane that is locally constant off finitely many lines is locally constant. Indeed, in a small disc meeting only lines through its center, the segment from the center to any point off the lines meets them nowhere else, so the function is constant on that segment. Some point interior to a cell has its image interior to a cell, so $A$ is invertible because $f$ is injective. We apply the fact twice.

First let $s$ be interior to a cell and let $f(s)$ lie in a flat chart. Near $f(s)$ the points of that chart come from the interior of the same cell, and off the lines carrying the edges in that chart the difference $f^{-1}(w)-A^{-1}w$ is locally constant. Hence it is constant near $f(s)$, and inverting shows that $f$ is locally $v\mapsto Av+c$ near every point interior to a cell, also when its image lies on an edge. Second, near an arbitrary point off the vertices, read in a chart about that point, the difference $f(v)-Av$ is therefore locally constant off the lines carrying the edges in that chart, hence constant.
\end{proof}

\section{The shapes of the cells}\label{sec:shapes}

In this section decks are integers. The shapes we define are periodic with period $4m$ and therefore descend to the gluing of Proposition~\ref{prop:cover}. On integer decks the circumferences are
\[
V_{a_{i,r}}=\sum_{j,l}n_{ijl}\,\ex(b_{j,r-l}),\qquad V_{b_{j,q}}=\sum_{i,l}n_{ijl}\,\ey(a_{i,q+l}).
\]

\begin{prop}\label{prop:shapes}
There are valid shapes $\sigma_0,\sigma_1,\sigma_2$, periodic in the deck with period $4m$, such that:
\begin{enumerate}
\item $\sigma_1$ has the same vectors $\ey$ as $\sigma_0$, and for each column $b$ the vector $\ex(b)$ of $\sigma_1$ is that of $\sigma_0$ plus an integer multiple of the circumference $V_b$ in $\sigma_0$;
\item $\sigma_2$ has the same vectors $\ex$ as $\sigma_1$, and for each row $a$ the vector $\ey(a)$ of $\sigma_2$ is that of $\sigma_1$ plus an integer multiple of the circumference $V_a$ in $\sigma_1$;
\item $\diag(x,x^{-1})$ sends $\ex(b_{j,q+1})$ and $\ey(a_{i,r+1})$ of $\sigma_2$ to $\ex(b_{j,q})$ and $\ey(a_{i,r})$ of $\sigma_0$.
\end{enumerate}
\end{prop}

The multiples used below are $0$ or $-1$ in (1) and $0$ or $+1$ in (2).

\subsection{Eigenvectors}

\begin{lem}\label{lem:eig}
There are vectors $\alpha,\beta,\alpha',\beta'\in\R^2$ with positive entries such that for all $i,j$
\begin{align*}
\sum_{j,l}n_{ijl}x^{l}\beta_j&=\kappa\alpha_i, & \sum_{i,l}n_{ijl}x^{-l}\alpha_i&=\kappa\beta_j,\\
\sum_{j,l}n_{ijl}x^{-l}\beta'_j&=\kappa\alpha'_i, & \sum_{i,l}n_{ijl}x^{l}\alpha'_i&=\kappa\beta'_j.
\end{align*}
\end{lem}

In matrix form the first line says $M(x)\beta=\kappa\alpha$ and $M^*(x)\alpha=\kappa\beta$, and the second says $M(x^{-1})\beta'=\kappa\alpha'$ and $M(x)^T\alpha'=\kappa\beta'$.

\begin{proof}
Take $\alpha=\beta=p$. Write $H=H(x)$; its entries are positive and $Hp=\kappa^2p$. Put $\alpha'=(H_{21}p_1,\ H_{12}p_2)$. Then
\[
(H^T\alpha')_1=H_{11}H_{21}p_1+H_{21}H_{12}p_2=H_{21}(Hp)_1=\kappa^2\alpha'_1,
\]
and similarly $(H^T\alpha')_2=\kappa^2\alpha'_2$. Put $\beta'=\kappa^{-1}M(x)^T\alpha'$. Since $H^T=M(x^{-1})M(x)^T$, we get $M(x^{-1})\beta'=\kappa\alpha'$.
\end{proof}

\subsection{Sides and rounds}
For weights $c,c'$ and integers $s,k$ put
\[
E_k(c,c';s)=(-1)^k\,(c\,x^{-s},\ c'\,x^{s}).
\]
For an integer $k$, called a \emph{round}, define
\[
\ex^{(k)}(b_{j,q})=E_k(\beta_j,\beta'_j;\,q+2mk),\qquad \ey^{(k)}(a_{i,r})=E_k(\alpha_i,\alpha'_i;\,r+m+2mk).
\]
Given functions $A,B\colon\Z\to\Z$, the shape $\sigma_{A,B}$ uses $\ey=\ey^{(A(r))}$ on rows at deck $r$ and $\ex=\ex^{(B(q))}$ on columns at deck $q$.

\begin{lem}\label{lem:round}
Let $k\in\Z$.
\begin{enumerate}
\item If $A(q+l)=k$ for all $l\in\cD$, then $\ex^{(k+1)}(b)=\ex^{(k)}(b)-V_b$ for $b=b_{j,q}$, with $V_b$ computed in $\sigma_{A,B}$.
\item If $B(r-l)=k+1$ for all $l\in\cD$, then $\ey^{(k+1)}(a)=\ey^{(k)}(a)+V_a$ for $a=a_{i,r}$, with $V_a$ computed in $\sigma_{A,B}$.
\end{enumerate}
\end{lem}

\begin{proof}
The identity $1-(X+X^{-1})X^{\mp1}=-X^{\mp2}$ with $X=x^m$ gives
\begin{equation}\label{eq:round}
E_{k+1}(c,c';s+2m)=E_k(c,c';s)-\kappa\,E_k(c,c';s+m).
\end{equation}
For (1) let $s=q+2mk$. By Lemma~\ref{lem:eig},
\[
V_b=\sum_{i,l}n_{ijl}E_k(\alpha_i,\alpha'_i;s+m+l)
\]
\[
=E_k\Bigl(\sum_{i,l}n_{ijl}x^{-l}\alpha_i,\ \sum_{i,l}n_{ijl}x^{l}\alpha'_i;\ s+m\Bigr)=\kappa E_k(\beta_j,\beta'_j;s+m),
\]
and \eqref{eq:round} applies. For (2) let $s=r+m+2mk$. The column $b_{j,r-l}$ in round $k+1$ has exponent $r-l+2m(k+1)=s+m-l$, so
\[
V_a=E_{k+1}\Bigl(\sum_{j,l}n_{ijl}x^{l}\beta_j,\ \sum_{j,l}n_{ijl}x^{-l}\beta'_j;\ s+m\Bigr)=-\kappa E_k(\alpha_i,\alpha'_i;s+m),
\]
and \eqref{eq:round} applies again.
\end{proof}

\begin{lem}\label{lem:valid}
If $B(q)\in\{A(q+l),\,A(q+l)+1\}$ for all $l\in\cD$ and $q\in\Z$, then $\sigma_{A,B}$ is valid.
\end{lem}

\begin{proof}
Put $X=x^m>1$, so that $\kappa<2X$. Each sum in Lemma~\ref{lem:eig} has positive terms, and the term for a given $(i,j,l)$ has coefficient $n_{ijl}\ge2$. Consider a cell with shift $l$ and let $k=A(q+l)$.

If $B(q)=k$, the exponents differ by $m+l$ and
\[
\det(\ex,\ey)=x^{m+l}\beta_j\alpha'_i-x^{-(m+l)}\beta'_j\alpha_i.
\]
From $2x^{-l}\alpha_i\le\kappa\beta_j$ and $2x^{-l}\beta'_j\le\kappa\alpha'_i$ we get $4x^{-2l}\alpha_i\beta'_j\le\kappa^2\beta_j\alpha'_i<4X^2\beta_j\alpha'_i$, so the determinant is positive.

If $B(q)=k+1$, the exponents differ by $l-m$, the signs are opposite, and
\[
\det(\ex,\ey)=x^{m-l}\beta'_j\alpha_i-x^{l-m}\beta_j\alpha'_i.
\]
From $2x^{l}\alpha'_i\le\kappa\beta'_j$ and $2x^{l}\beta_j\le\kappa\alpha_i$ we get $4x^{2l}\alpha'_i\beta_j<4X^2\beta'_j\alpha_i$, so the determinant is positive.
\end{proof}

\subsection{The staggered schedule}
Define the counters
\[
k_a(r)=-\Bigl\lfloor\frac r{2m}\Bigr\rfloor,\qquad k_b(q)=k_a(q-m+1).
\]
Thus higher decks have undergone fewer rounds. Let $\sigma_0=\sigma_{A,B}$ with $A=k_a$, $B=k_b$; let $\sigma_1$ use $A=k_a$ and $B(q)=k_b(q-1)$; let $\sigma_2$ use $A(r)=k_a(r-1)$ and $B(q)=k_b(q-1)$.

\begin{proof}[Proof of Proposition~\ref{prop:shapes}]
\emph{Validity.} If $0\le t-s<2m$, then $k_a(s)-k_a(t)\in\{0,1\}$. For a cell with $|l|<m$ the difference $B(q)-A(q+l)$ is $k_a(s)-k_a(t)$ with $(s,t)=(q-m+1,\,q+l)$ in $\sigma_0$, $(q-m,\,q+l)$ in $\sigma_1$ and $(q-m,\,q+l-1)$ in $\sigma_2$. In each case $0\le t-s<2m$, and Lemma~\ref{lem:valid} applies.

\emph{Periodicity.} Raising the deck by $4m$ lowers each counter by $2$, which leaves the exponent and the sign unchanged.

\emph{Step (1).} The counter $k_b(q-1)$ equals $k_b(q)$ unless $q-m+1$ is a multiple of $2m$, in which case it equals $k_b(q)+1$. In that case all $q+l$ lie in $[q-m+1,\,q+m-1]$, inside one block of length $2m$, so $k_a(q+l)=k_b(q)$. Lemma~\ref{lem:round}(1) gives the multiple $-1$.

\emph{Step (2).} The counter $k_a(r-1)$ equals $k_a(r)$ unless $r$ is a multiple of $2m$, in which case it equals $k_a(r)+1$. In that case the column at deck $r-l$ has counter $k_b(r-l-1)=k_a(r-l-m)$ in $\sigma_1$, and $r-l-m\in[r-2m+1,\,r-1]$, so this counter is $k_a(r)+1$. Lemma~\ref{lem:round}(2) gives the multiple $+1$.

\emph{Step (3).} In $\sigma_2$ the column at deck $q+1$ has counter $k_b(q)$ and exponent one larger than the column at deck $q$ in $\sigma_0$. Since $\diag(x,x^{-1})E_k(c,c';s+1)=E_k(c,c';s)$, the claim follows, and likewise for rows.
\end{proof}

So in each period of $4m$ decks, two decks of columns and two decks of rows change.

\section{Re-cutting and the pseudo-Anosov map}\label{sec:recut}

Two shapes on one gluing that differ by integer multiples of circumferences describe the same flat surface, cut differently into parallelograms. This section makes that precise. We treat rows and columns uniformly and call either a \emph{lane}. For a lane with $N$ cells in cyclic order, let $d_0,\dots,d_{N-1}$ be the sides of its cells along the lane, $V=d_0+\dots+d_{N-1}$ its circumference, and $e$ the side crossing it. For a column, $d_a$ are the vectors $\ey$ and $e=\ex$; for a row it is the reverse. Let $\epsilon=+1$ for columns and $\epsilon=-1$ for rows, so that validity reads $\epsilon\det(e,d_a)>0$.

\begin{lem}\label{lem:frame}
Let $k\in\R$ and $e'=e-kV$, and suppose $\epsilon\det(e,d_a)>0$ and $\epsilon\det(e',d_a)>0$ for all $a$. Then there is an invertible linear change of coordinates on $\R^2$ in which every $d_a$ has two positive coordinates, while $e$ and $e'$ have positive first and negative second coordinate.
\end{lem}

\begin{proof}
Put $u(z)=\epsilon\det(e,z)$, $w(z)=\epsilon\det(z,V)$ and $\Delta=\epsilon\det(e,V)>0$. Then $(u,w)(e)=(0,\Delta)$ and $(u,w)(e')=(-k\Delta,\Delta)$, and the hypotheses say $u(d_a)>0$ and $u(d_a)+k\,w(d_a)>0$. Let $k^+=\max(k,0)$ and $k^-=\max(-k,0)$. The functions $u+k^+w$ and $u-k^-w$ are, in some order, $u$ and $u+kw$. Choose $\eta>0$ small enough that
\[
z\mapsto\bigl(u(z)+(k^++\eta)w(z),\ u(z)-(k^-+\eta)w(z)\bigr)
\]
still has two positive coordinates on every $d_a$. On $e$ and $e'$ the first coordinate is at least $\eta\Delta$ and the second at most $-\eta\Delta$. The map is invertible because $k^++k^-+2\eta>0$ and $\Delta z=u(z)V+w(z)e$.
\end{proof}

\begin{lem}\label{lem:band}
Work in coordinates as in Lemma~\ref{lem:frame}, with $k\in\Z$. Let $\Lambda\colon\R\to\R^2$ be the polygonal path with $\Lambda(0)=0$ that traverses $d_{a\bmod N}$ linearly on $[a,a+1]$, so that $\Lambda(s+N)=\Lambda(s)+V$. Put $\Phi_e(s,t)=\Lambda(s)+te$. Then $\Phi_e$ and $\Phi_{e'}$ are homeomorphisms of the plane mapping the strip $\R\times[0,1]$ onto the same region. The map $\Psi=\Phi_{e'}^{-1}\circ\Phi_e$ preserves the strip, commutes with $(s,t)\mapsto(s+N,t)$, and satisfies $\Psi(s,0)=(s,0)$ and $\Psi(s,1)=(s+kN,1)$.
\end{lem}

\begin{proof}
Since $\det(e,d_a)>0$, the function $s\mapsto\det(e,\Lambda(s))$ is an increasing homeomorphism of $\R$. Given $z$, there is a unique $s$ with $\det(e,\Lambda(s))=\det(e,z)$, and then a unique $t$ with $z=\Lambda(s)+te$; both depend continuously on $z$. The first coordinate of $\Lambda$ is also an increasing homeomorphism, so the path is the graph of an increasing function $\Gamma$. Comparing $\det(e,\cdot)$ at $\Lambda(s)$ and at the point of the graph vertically aligned with $z=\Phi_e(s,t)$ shows that $t\ge0$ exactly when $z$ lies on or below the graph. Likewise $t\le1$ exactly when $z-e$ lies on or above it. Hence $\Phi_e(\R\times[0,1])$ is the region between the graph and its translate by $e$. Translating the graph by $e'=e-kV$ gives the same curve. The remaining claims follow from $\Lambda(s)+e=\Lambda(s+kN)+e'$ and from equivariance of both parametrizations.
\end{proof}

\begin{prop}\label{prop:recut}
Let $\sigma,\sigma'$ be valid shapes on a gluing. Suppose either that they have the same $\ey$ and $\ex$ changes on each column $b$ by an integer multiple of $V_b$, or that they have the same $\ex$ and $\ey$ changes on each row $a$ by an integer multiple of $V_a$. Then there is a homeomorphism $h$ of the surface that is a translation from the flat coordinates of $\sigma$ to those of $\sigma'$: as $z$ ranges over any one closed cell, the difference between the flat coordinates of $h(z)$ in $\sigma'$, read in some cell containing $h(z)$, and of $z$ in $\sigma$ takes finitely many values.
\end{prop}

\begin{proof}
Parametrize each lane by $\R\times[0,1]$, the square $[a,a+1]\times[0,1]$ going onto its $a$-th cell. Choose coordinates by Lemma~\ref{lem:frame} separately in each lane and take the map $\Psi$ of Lemma~\ref{lem:band}. It descends to the annulus $\R/N\Z\times[0,1]$ and fixes both boundary circles pointwise. The maps on all lanes therefore fit together into a continuous map $h$ of the surface, whose inverse is built in the same way with $\sigma$ and $\sigma'$ exchanged. In flat coordinates $\Phi_e$ on the $a$-th square is the flat parametrization of that cell in $\sigma$, translated by $\Lambda(a)$, and similarly for $\Phi_{e'}$ and $\sigma'$. As $\Phi_{e'}\circ\Psi=\Phi_e$ and the image of one square meets finitely many squares, the differences are among finitely many vectors $\Lambda(a)-\Lambda(a')$.
\end{proof}

The property in Proposition~\ref{prop:recut} is preserved under composition, since the differences of the composite are sums of differences of the two maps. Between interior points of cells the difference is continuous with finitely many values, hence locally constant.

\begin{proof}[Proof of Theorem~\ref{thm:direct}]
Take the surface $S$ and the shift $\tau$ of Proposition~\ref{prop:cover} and the shapes of Proposition~\ref{prop:shapes}. By periodicity the shapes descend to valid shapes on the gluing, with the same circumferences. Proposition~\ref{prop:recut} gives $h_1$ from $\sigma_0$ to $\sigma_1$ and $h_2$ from $\sigma_1$ to $\sigma_2$. Put $f=\tau^{-1}\circ h_2\circ h_1$. The map $\tau^{-1}$ carries the cell at deck $q+1$ to the cell at deck $q$ by the identity in cell coordinates, and by Proposition~\ref{prop:shapes}(3) this is $\diag(x,x^{-1})$ from the flat coordinates of $\sigma_2$ to those of $\sigma_0$. So $f$ is locally $v\mapsto\diag(x,x^{-1})v+c$ in the flat coordinates of $\sigma_0$ between cell interiors. By Lemma~\ref{lem:flat}, $f$ is affine with derivative $\diag(x,x^{-1})$ for the translation structure of $\sigma_0$. This derivative has determinant $1$ and the flat coordinates are compatible with the orientation of $S$, so $f$ preserves orientation. Since $x>1$ and $S$ has genus at least $2$, the number $x$ is realized.
\end{proof}

\begin{rem}[Motivation; not formalized]\label{rem:torus}
The construction was found by thinking of $S$ as another fibre of a mapping torus. Let $\widetilde S$ be the infinite cyclic cover obtained by letting decks range over $\Z$ and keeping the orders chosen in the proof of Proposition~\ref{prop:cover}, with deck generator $\tau$, and let $S_0=\widetilde S/\langle\tau\rangle$, a surface with two rows and two columns. Let $T_A$ and $T_B$ be the multitwists along its rows and columns. On the free $\Z[t^{\pm1}]$-module spanned by the lifted curves, one round $T_AT_B$ acts by
\[
F=\begin{pmatrix}1&M\\0&1\end{pmatrix}\begin{pmatrix}1&0\\-M^*&1\end{pmatrix},
\]
and Lemma~\ref{lem:round} is the statement that the two coordinates of the vector of sides $(\ey(a_{i,0}),\ex(b_{j,0}))$ in one round are eigenvectors of $F(x)$ and $F(x^{-1})$, which have the same eigenvalues, for the eigenvalues $-x^{-2m}$ and $-x^{2m}$ respectively. In the mapping torus of $(T_AT_B)^2$, consider the class $[4m,1]$ that takes the value $4m$ on the deck transformation of $\widetilde S\times\R$ induced by $(T_AT_B)^2$ and $1$ on $\tau$. The generator of its kernel shifts by $4m$ decks and undoes two rounds, which is the periodicity of our shapes, and the return map advances the staggered front by one deck. The informal argument from which the proof was formalized obtained Theorem~\ref{thm:direct} in that setting from Fried's theory of fibred cones \cite{Fr79,Fr82,Fr85}. That $S$ is homeomorphic to this fibre and $f$ conjugate to its return map is neither formalized nor needed.
\end{rem}

\section{The roots and the generators}\label{sec:roots}

The algebraic half of the proof establishes the following.

\begin{res}\label{thm:core}
For every bi-Perron number $\lambda$ there are a datum, an integer $m$ below which it lies, and a vector in $\R^2$ with positive entries solving the datum at $(\mu(\lambda),m)$.
\end{res}

\subsection{The roots}

\begin{lem}\label{lem:mu}
Let $\lambda$ be bi-Perron and $\mu=\mu(\lambda)$. Then $\mu$ is bi-Perron, $-\mu^{-1}$ is not conjugate to $\mu$, and every conjugate $z\ne\mu$ of $\mu$ equals $\mu^{-1}$ or satisfies $\mu^{-1}<|z|<\mu$.
\end{lem}

\begin{proof}
Only the case $\mu=\lambda^2$ needs proof. The conjugates of $\lambda^2$ are the squares $z^2$ of the conjugates $z$ of $\lambda$. If $z\ne\lambda$, then $|z^2|<\lambda^2$, and either $\lambda^{-2}<|z^2|$ or $z=\pm\lambda^{-1}$ and $z^2=\lambda^{-2}$. So $\mu$ is bi-Perron and conjugate to $\mu^{-1}$. By the argument in the proof of Lemma~\ref{lem:equiv}, $-\mu^{-1}$ is not a conjugate.
\end{proof}

Fix $\lambda$ and $\mu=\mu(\lambda)$ for the rest of the algebraic part.

\begin{lem}\label{lem:roots}
Let $\Theta$ be the set of conjugates of $\mu$ and their inverses, and $d=|\Theta|$. Then $\Theta$ is closed under inversion and complex conjugation, and every $\theta\in\Theta\setminus\{\mu,\mu^{-1}\}$ satisfies $\mu^{-1}<|\theta|<\mu$. For every $k\in\Z$ there are integers $c_0,\dots,c_{d-1}$ with $\theta^k=\sum_{l<d}c_l\theta^l$ for all $\theta\in\Theta$.
\end{lem}

\begin{proof}
The bounds follow from Lemma~\ref{lem:mu}. Let $g\in\Z[X]$ be the minimal polynomial of $\mu$; its constant term is $\pm1$ because $\mu$ is a unit. Put $\chi=g$ if $\mu^{-1}$ is conjugate to $\mu$, and otherwise let $\chi$ be the product of $g$ with the minimal polynomial of $\mu^{-1}$, as in \cite[proof of Proposition~7]{LP}. Then $\chi$ is monic of degree $d$ (two distinct irreducible polynomials share no root) with constant term $\pm1$ and vanishes on $\Theta$. The relation $\chi(\theta)=0$ expresses $\theta^d$ through lower powers and $\theta^{-1}$ through the powers $1,\dots,\theta^{d-1}$, and induction in both directions gives the claim.
\end{proof}

\subsection{Functions on the roots}
Let $\C^\Theta$ be the algebra of functions $\Theta\to\C$ with pointwise operations. Write $\xi\in\C^\Theta$ for the inclusion $\xi(\theta)=\theta$, put $\iota(z)(\theta)=z(\theta^{-1})$, and let $\cO=\Z[\xi,\xi^{-1}]\subset\C^\Theta$. A function $z$ is \emph{symmetric} if $z(\bar\theta)=\overline{z(\theta)}$. The symmetric functions form a real algebra $\mathcal{E}_0$, which contains $\cO$. All norms on finite products of $\C$ or $\R$ are maximum norms.

\begin{lem}\label{lem:good}
Every bounded subset of $\cO$ is finite, and $\Q\cO$ is dense in $\mathcal{E}_0$: for every $z\in\mathcal{E}_0$ and $\eta>0$ there are $g\in\cO$ and an integer $K\ge1$ with $\|g/K-z\|<\eta$.
\end{lem}

\begin{proof}
The functions $1,\xi,\dots,\xi^{d-1}$ form a complex basis of $\C^\Theta$ by the Vandermonde determinant, and by Lemma~\ref{lem:roots} they span $\cO$ over $\Z$. Bounded elements of $\cO$ therefore have bounded integer coefficients. A symmetric $z$ has real coefficients in this basis, since conjugating the coefficients gives $z$ again. Approximating them by rationals with a common denominator gives $g/K$.
\end{proof}

\subsection{Generators}
Let $\mathcal{E}_\C=(\C^\Theta)^2\times(\C^\Theta)^2$, with elements $Z=(X,Y)$, and let $\mathcal{E}\subset\mathcal{E}_\C$ be the real subspace where all four components are symmetric. For $q=(q_1,q_2)\in(\C^\Theta)^2$, $i,j\in\{1,2\}$ and $z\in\C^\Theta$ put
\[
E^q_{ij}(z)=\bigl(z\,q_j\,e_i,\ \iota(z)\,q_i\,e_j\bigr)\in\mathcal{E}_\C,
\]
and let $W(q)\subset\mathcal{E}_\C$ be the subspace cut out by
\[
\sum_i q_i(\theta^{-1})X_i(\theta)=\sum_j q_j(\theta)\,Y_j(\theta^{-1})\qquad\text{for all }\theta\in\Theta.
\]
Call $q$ \emph{admissible} if $q_i(\theta)\ne0$ for all $i,\theta$.

A \emph{term} is a triple $(i,j,l)$ with $l\in\Z$. For $p\in\cO^2$ write $G_{ijl}=E^p_{ij}(\xi^l)$, let $\mathcal{L}$ be the abelian group generated by all $G_{ijl}$, and put $T_m=(\xi^m+\xi^{-m})(p,p)$.

\begin{lem}\label{lem:gen}
\begin{enumerate}
\item $E^q_{ij}(z)\in W(q)$. If $q$ and $z$ are symmetric, so is $E^q_{ij}(z)$.
\item If $q$ is admissible, every $Z\in W(q)$ is a sum $E^q_{11}(z_{11})+E^q_{21}(z_{21})+E^q_{12}(z_{12})$.
\item $\mathcal{L}\subset W(p)$ and $T_m\in\mathcal{L}$.
\end{enumerate}
\end{lem}

\begin{proof}
(1) Both sides of the defining equation equal $z(\theta)q_i(\theta^{-1})q_j(\theta)$. Inversion commutes with conjugation.

(2) Put $z_{12}=\iota(Y_2/q_1)$, $z_{21}=X_2/q_1$ and $z_{11}=(X_1-z_{12}q_2)/q_1$. The sum agrees with $Z$ in $X_1$, $X_2$ and $Y_2$. The difference lies in $W(q)$ and is supported on $Y_1$, so its $Y_1$ vanishes because $q_1$ vanishes nowhere.

(3) $\mathcal{L}\subset W(p)$ by (1), and $T_m=\sum_i\bigl(G_{ii,m}+G_{ii,-m}\bigr)$.
\end{proof}

If $\sum n_{ijl}G_{ijl}=T_m$ for the counts of a datum lying below $m$, then evaluating at $\theta=\mu$ shows that $(p_1(\mu),p_2(\mu))$ solves the datum at $(\mu,m)$. The next two sections produce such counts.

\section{Positive real coefficients}\label{sec:real}

\subsection{Scales and limit systems}
For $\theta\in\Theta$ with $|\theta|\ne1$ let $\theta^\sharp$ be the element of $\{\theta,\theta^{-1}\}$ of larger modulus, and put $\theta^\sharp=1$ when $|\theta|=1$. Let $\xi^\sharp(\theta)=\theta^\sharp$. For an integer $t\ge0$ let $\cN_t$ act on $\mathcal{E}_\C$ by multiplying every coordinate at $\theta$ by $(\theta^\sharp)^{-t}$. Since $\theta$ and $\theta^{-1}$ receive the same factor, $\cN_t$ preserves $W(q)$ and $\mathcal{E}$, and $\cN_tE^q_{ij}(z)=E^q_{ij}((\xi^\sharp)^{-t}z)$. Moreover
\[
\|\cN_tZ\|\le\mu\,\|\cN_{t+1}Z\|,\qquad\|\cN_{t+1}Z\|\le\|\cN_tZ\|.
\]

Let $I$ be the set of indices $\tau=(i,j,s,\epsilon)$ with $i,j\in\{1,2\}$, $0\le s<d$ and $\epsilon=\pm1$, so $|I|=8d$. At scale $t$ the index $\tau$ stands for the term $(i,j,\epsilon(t-s))$. For $q\in\mathcal{E}_0^2$ the system $L_t$ has columns $L_t(\tau)=\cN_tE^q_{ij}(\xi^{\epsilon(t-s)})$. For a system $L$ of vectors indexed by $I$ and coefficients $c\in\R^I$ or $\C^I$ write $Lc=\sum_\tau c_\tau L(\tau)$.

A \emph{phase} is a symmetric function $\omega\in\C^\Theta$ with $|\omega(\theta)|=1$ when $|\theta|=1$ and $\omega(\theta)=1$ otherwise. The set $\Omega$ of phases is compact. Let $\omega_t\in\Omega$ be given by $\omega_t(\theta)=\theta^t$ for $|\theta|=1$. For $\omega\in\Omega$ define
\[
\phi^\omega_{s,+1}(\theta)=\begin{cases}\omega(\theta)\,\theta^{-s}&|\theta|\ge1,\\0&|\theta|<1,\end{cases}\qquad
\phi^\omega_{s,-1}(\theta)=\begin{cases}\omega(\theta)^{-1}\,\theta^{s}&|\theta|\le1,\\0&|\theta|>1.\end{cases}
\]
The \emph{limit system} $L_{q,\omega}$ has columns $E^q_{ij}(\phi^\omega_{s,\epsilon})$. They lie in $W(q)\cap\mathcal{E}$ and depend continuously on $\omega$. Note that $|\phi^\omega_{s,\epsilon}|\le1$ and $\phi^\omega_{s,\epsilon}(\theta^{-1})=\phi^\omega_{s,-\epsilon}(\theta)$.

\begin{lem}\label{lem:limit}
There are $C_1\ge0$ and $\gamma>1$ such that $\|L_t(\tau)-L_{q,\omega_t}(\tau)\|\le C_1\gamma^{-t}$ for $t\ge d$ and $\tau\in I$.
\end{lem}

\begin{proof}
Take $C_1=\|q\|$ and $\gamma=\min\{|\theta|:\theta\in\Theta,\ |\theta|>1\}$. Compare $(\theta^\sharp)^{-t}\theta^{\epsilon(t-s)}$ with $\phi^{\omega_t}_{s,\epsilon}(\theta)$. They agree except where the latter vanishes. There the former has modulus $|\theta^\sharp|^{s-2t}\le\gamma^{-t}$, because $t-s\ge0$.
\end{proof}

\begin{lem}\label{lem:interp}
There is $C_0\ge0$ such that for every $\omega\in\Omega$ and $z\in\C^\Theta$ there are complex coefficients $c_{s,\epsilon}$ with $\sum_{s,\epsilon}c_{s,\epsilon}\phi^\omega_{s,\epsilon}=z$ and $|c_{s,\epsilon}|\le C_0\|z\|$. Consequently, if $q$ is admissible, the columns of $L_{q,\omega}$ span $W(q)$ over $\C$.
\end{lem}

\begin{proof}
By invertibility of the Vandermonde matrices, choose $(c_{s,-1})_s$ with $\sum_sc_{s,-1}\theta^s$ equal to $z(\theta)$ for $|\theta|<1$ and to $0$ otherwise, and $(c_{s,+1})_s$ with $\sum_sc_{s,+1}\theta^{-s}=\omega(\theta)^{-1}z(\theta)$ for all $\theta$. These depend linearly on data of norm at most $\|z\|$, through fixed matrices. The last claim follows from Lemma~\ref{lem:gen}(2).
\end{proof}

If the columns of a system $L$ and the vector $w=Lc$ lie in $\mathcal{E}$ for some $c\in\C^I$, then also $L(\operatorname{Re}c)=w$. Indeed, applying the involution $z\mapsto(\theta\mapsto\overline{z(\bar\theta)})$ to every component shows $L\bar c=w$.

\subsection{Uniformly bounded solutions}

\begin{lem}\label{lem:persist}
Let $L^0$ be a system of vectors in $\C^J$, indexed by a finite set $I$. There are $C,\eta>0$ such that every system $L$ with $\|L(\tau)-L^0(\tau)\|\le\eta$ for all $\tau$ has rank at least that of $L^0$, and if the ranks agree, every $w$ in the span of $L$ is $Lc$ for some $c\in\C^I$ with $\|c\|\le C\|w\|$.
\end{lem}

\begin{proof}
Let $U$ be the span of $L^0$ and $R\colon U\to\C^I$ a linear right inverse, with $\|Ru\|\le C'\|u\|$ for some $C'>0$. For small $\eta$ the map $Au=LRu$ satisfies $\|Au-u\|\le\|u\|/2$, so $\|u\|\le2\|Au\|$ and $A$ is injective. If the ranks agree, $A(U)$ is the span of $L$, and $c=Ru$ works with $C=2C'$.
\end{proof}

\begin{lem}\label{lem:uniform}
Let $q\in\mathcal{E}_0^2$ be admissible. There are an integer $t_0\ge2d$ and constants $\kappa_1>0$, $\varrho\ge0$ such that for all $t\ge t_0$ every column satisfies $\|L_t(\tau)\|\le\varrho$ and every $w\in W(q)\cap\mathcal{E}$ is $L_tc$ for some $c\in\R^I$ with $\|c\|\le\kappa_1\|w\|$.
\end{lem}

\begin{proof}
Apply Lemma~\ref{lem:persist} to each $L_{q,\omega}$. Since the columns of $L_{q,\omega}$ span $W(q)$ by Lemma~\ref{lem:interp}, a nearby system with columns in $W(q)$ has the same rank and spans $W(q)$. By continuity in $\omega$, the same $C$ and the radius $\eta/2$ serve for all phases near $\omega$. Taking a finite subcover of the compact set $\Omega$ makes the constants $C,\eta$ uniform over $\Omega$. Also the columns of all $L_{q,\omega}$ are bounded. For large $t$, Lemma~\ref{lem:limit} puts $L_t$ within $\eta$ of $L_{q,\omega_t}$. Take real parts.
\end{proof}

\subsection{Choice of the eigenvector}
Let $\mathbf{1}_\mu\in\mathcal{E}_0$ be the indicator function of $\{\mu,\mu^{-1}\}$, and for $q\in\mathcal{E}_0^2$ put $y_q=\mathbf{1}_\mu\,(q,q)$.

\begin{lem}\label{lem:choose}
There are $p\in\cO^2$ and real numbers $\nu,\delta>0$ such that $q=\nu p$ is admissible, $p_i(\mu)>0$ for $i=1,2$, and for every $\omega\in\Omega$ there is $c\in\R^I$ with $L_{q,\omega}c=y_q$ and $c_\tau\ge\delta$ for all $\tau$.
\end{lem}

\begin{proof}
We take $q=(1,v)$. For functions $z_{ij}\in\C^\Theta$ the vector $\sum_{i,j}E^q_{ij}(z_{ij})$ has $X_i=\sum_jz_{ij}q_j$ and $Y_j=\sum_i\iota(z_{ij})q_i$.

Let $\hat c_{s}=\mu^s/(2d)$ and $\hat z=\sum_{s,\epsilon}\hat c_s\phi^\omega_{s,\epsilon}$. Then $\iota(\hat z)=\hat z$, $\hat z(\mu)=\sum_{s<d}\frac1{2d}=\frac12$, and $\|\hat z\|\le B_0:=\sum_{s,\epsilon}\hat c_s$. Let $\hat v=2\cdot\mathbf{1}_\mu-1$. Then $\hat z\,(1+\hat v)=\mathbf{1}_\mu=\mathbf{1}_\mu\hat v$, so with $v=\hat v$ the coefficients $\hat c_s$ on every index solve the equation exactly.

For general $v$ put $r_i=\mathbf{1}_\mu q_i-\hat z\,(1+v)$, the residual in both $X_i$ and $Y_i$. Then $r_1=-\hat z\,(v-\hat v)$ and $r_2=(\mathbf{1}_\mu-\hat z)(v-\hat v)$. The residual is $\sum_{i,j}E^q_{ij}(z_{ij})$ for
\[
z_{21}=r_2,\qquad z_{12}=\iota(r_2),\qquad z_{11}=r_1-v\,\iota(r_2),\qquad z_{22}=0.
\]
Indeed $X_1$, $X_2$ and $Y_2$ come out right, and $Y_1=\iota(r_1)-\iota(v)r_2+\iota(r_2)v$, which equals $r_1$ by direct expansion using invariance of $\mathbf{1}_\mu$ and $\hat z$ under $\iota$.

Put $\delta=1/(4d)$, so $\hat c_s\ge2\delta$. Choose $\eta\in(0,\frac12]$ with $3C_0(1+B_0)\eta\le\delta$. If $\|v-\hat v\|\le\eta$, then $\|v\|\le2$, $\|r_i\|\le(1+B_0)\eta$ and $\|z_{ij}\|\le3(1+B_0)\eta$. Realize each $z_{ij}$ by Lemma~\ref{lem:interp} with corrections of modulus at most $\delta$, add them to $\hat c_s$, and take real parts when $v$ is symmetric.

Finally use Lemma~\ref{lem:good} to find $g\in\cO$ and $K\ge1$ with $\|g/K-\hat v\|<\eta$, and put $p=(K,g)$, $\nu=1/K$, $v=g/K$. Then $v$ vanishes nowhere and $v(\mu)\ge\frac12$.
\end{proof}

\section{Integral coefficients}\label{sec:descent}

Fix $p$, $\nu$, $\delta$ and $q=\nu p$ from Lemma~\ref{lem:choose}, and then $t_0$, $\kappa_1$, $\varrho$ from Lemma~\ref{lem:uniform}. The ladder of scales is $t_k=t_0+k$ for $k=0,1,2,\dots$. Put $\widehat{\cN}_k=\nu\cN_{t_k}$. It maps $\mathcal{L}$ into $W(q)\cap\mathcal{E}$, since $W(q)=W(p)$ because $q=\nu p$, and $\widehat{\cN}_kG_{ij,\epsilon(t_k-s)}=L_{t_k}(i,j,s,\epsilon)$.

A \emph{combination} is a finitely supported function $f$ from terms to $\Z$, with value $[f]=\sum f_{ijl}G_{ijl}$. For $z\in\Z^I$ let $f_k(z)$ be the combination that puts $z_\tau$ on the term of $\tau$ at scale $t_k$. Rounding $c\in\R^I$ coordinatewise to nearest integers $\tilde c$ gives $\|\widehat{\cN}_k[f_k(\tilde c)]-L_{t_k}c\|\le\varrho_0$, where $\varrho_0=|I|\varrho$. Contributions of different scales to the same term add up.

\subsection{The bottom}
The set $F=\{Z\in\mathcal{L}:\|\widehat{\cN}_0Z\|\le\varrho_0\}$ is finite by Lemma~\ref{lem:good}, since the components of elements of $\mathcal{L}$ lie in $\cO$ and $\|Z\|\le\nu^{-1}\mu^{t_0}\|\widehat{\cN}_0Z\|$. For each $Z\in F$ choose a combination $f_Z$ with $[f_Z]=Z$. Let $\mathcal{B}_0$ be the finite set consisting of the eight terms with shift $0$ or $1$ and all terms in the supports of the $f_Z$. Let the integer $N_0$ bound $|f_Z|$ on $\mathcal{B}_0$ for all $Z\in F$, and let $b_0$ be the combination equal to $N_0+2$ on $\mathcal{B}_0$. Then for $Z\in F$ the combination $f_Z+b_0$ is at least $2$ on $\mathcal{B}_0$ and vanishes elsewhere.

Let $\cD_0$ be the set of shifts occurring in $\mathcal{B}_0$, let $a=1+\max_{l\in\cD_0}|l|$, and let $b_1$ be the combination equal to $2$ on all four terms of every shift in $\cD_0$.

\subsection{Descent}

\begin{lem}\label{lem:descend}
Put $N_1=\lceil\kappa_1\mu\varrho_0\rceil+3$ and $r_k=b_0+\sum_{k'\le k}f_{k'}(N_1,\dots,N_1)$. For every $k\ge0$ and $Z\in\mathcal{L}$ with $\|\widehat{\cN}_kZ\|\le\mu\varrho_0$ there is a combination $f$ with $[f]=Z+[r_k]$ that is at least $2$ on every term of the support of $r_k$ and vanishes elsewhere.
\end{lem}

\begin{proof}
By Lemma~\ref{lem:uniform} choose $c$ with $L_{t_k}c=\widehat{\cN}_kZ$ and $\|c\|\le\kappa_1\mu\varrho_0$, and let $\tilde c$ be its rounding. Then $\tilde c_\tau+N_1\ge2$ for all $\tau$, and $Z'=Z-[f_k(\tilde c)]$ satisfies $\|\widehat{\cN}_kZ'\|\le\varrho_0$. If $k=0$, take $f=f_{Z'}+b_0+f_0(\tilde c+N_1)$. If $k>0$, then $\|\widehat{\cN}_{k-1}Z'\|\le\mu\varrho_0$; apply induction to $Z'$ and add $f_k(\tilde c+N_1)$.
\end{proof}

\subsection{The top scale}
For $k\ge0$ put $m_k=t_k+k+a$ and $T'_k=T_{m_k}-[b_1]\in\mathcal{L}$.

\begin{lem}\label{lem:top}
As $k\to\infty$, $w_k=\mu^{-(k+a)}\widehat{\cN}_kT'_k$ tends to $y_q$. For all large $k$ there is $c\in\R^I$ with $L_{t_k}c=w_k$ and $c_\tau\ge\delta/2$ for all $\tau$.
\end{lem}

\begin{proof}
Write $t=t_k$ and $h=k+a$. The contribution of $[b_1]$ has norm at most $\mu^{-h}\|\widehat{\cN}_0[b_1]\|$. At a root $\theta$ off the circle, with $b=\theta^\sharp$, the factor in front of $q$ coming from $T_{m_k}$ is
\[
\mu^{-h}b^{-t}(b^{t+h}+b^{-t-h})=(b/\mu)^h+\mu^{-h}b^{-2t-h}.
\]
The second term tends to $0$. The first equals $1$ if $\theta=\mu^{\pm1}$ and tends to $0$ otherwise, by Lemma~\ref{lem:roots}. On the circle the factor has modulus at most $2\mu^{-h}$.

If the second claim failed, there would be $k_n\to\infty$ without such $c$. Passing to a subsequence, $\omega_{t_{k_n}}\to\omega\in\Omega$. Take $c$ from Lemma~\ref{lem:choose} for this $\omega$. By Lemma~\ref{lem:limit} and continuity, $w_{k_n}-L_{t_{k_n}}c\to0$. Correcting by a solution $e$ of this difference from Lemma~\ref{lem:uniform}, with $\|e\|\le\delta/2$ for large $n$, gives the coefficients $c+e$, a contradiction.
\end{proof}

\begin{prop}\label{prop:integral}
There are a datum, an integer $m$ below which it lies, and a vector in $\R^2$ with positive entries solving the datum at $(\mu,m)$.
\end{prop}

\begin{proof}
We show that for all large $k$ there is a datum lying below $m=m_k$ that $(p_1(\mu),p_2(\mu))$ solves at $(\mu,m_k)$. Each summand $f_{k'}(N_1,\dots,N_1)$ of $r_k$ has value of $\widehat{\cN}_k$-norm at most $N_1\varrho_0$ (this holds at scale $t_{k'}$, and $\|\cN_tZ\|$ is nonincreasing in $t$), so $\|\widehat{\cN}_k[r_k]\|=O(k+1)$. Choose $c'$ by Lemma~\ref{lem:uniform} with $L_{t_k}c'=\widehat{\cN}_k[r_k]$ and $\|c'\|=O(k+1)$, and $c$ by Lemma~\ref{lem:top}. For large $k$ every coordinate of $u=\mu^{k+a}c-c'$ is at least $1$, so its rounding $\tilde u$ is nonnegative. Now $L_{t_k}u=\widehat{\cN}_k(T'_k-[r_k])$, and $Z=T'_k-[r_k]-[f_k(\tilde u)]$ satisfies $\|\widehat{\cN}_kZ\|\le\varrho_0$.

Let $f$ be given by Lemma~\ref{lem:descend} and put $n=f+f_k(\tilde u)+b_1$. Then $[n]=T_{m_k}$. Let $\cD$ be the union of $\cD_0$ and the shifts $\pm(t_{k'}-s)$ for $k'\le k$ and $s<d$. For $l\in\cD_0$ all four counts are at least $2$ because of $b_1$, and for the other $l\in\cD$ because all four pairs $(i,j)$ occur at each scale. Every $l\in\cD$ satisfies $|l|<a\le m_k$ or $|l|\le t_k<m_k$, and $0,1\in\cD_0$. Evaluating at $\mu$ shows that $(p_1(\mu),p_2(\mu))$ solves the datum, and its entries are positive by Lemma~\ref{lem:choose}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:core}]
Lemmas~\ref{lem:mu}, \ref{lem:roots} and~\ref{lem:good} supply $\Theta$ and $\cO$. Choose $p$ by Lemma~\ref{lem:choose} and apply Proposition~\ref{prop:integral}.
\end{proof}

\section{Proofs of Theorem~\ref{thm:main} and its corollaries}\label{sec:end}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $\lambda$ be bi-Perron. Theorem~\ref{thm:core} gives a datum lying below some $m$ and a vector with positive entries solving it at $(\mu(\lambda),m)$. Since $\mu(\lambda)>1$ by Lemma~\ref{lem:mu}, Theorem~\ref{thm:direct} realizes $\mu(\lambda)$.
\end{proof}

\begin{proof}[Proof of Corollaries~\ref{cor:fried} and~\ref{cor:fried2}]
The number $\mu(\lambda)$ is $\lambda^k$ with $k=1$ or $k=2$, which gives Corollary~\ref{cor:fried}. If $\beta$ satisfies Fried's condition, it is bi-Perron by Lemma~\ref{lem:equiv}, and Corollary~\ref{cor:fried} applies.
\end{proof}

\begin{lem}\label{lem:trace}
Let $\gamma>2$ be a real algebraic integer whose other conjugates $\gamma'$ satisfy $2<|\gamma'|<\gamma-2$, and let $\alpha>1$ solve $\alpha+\alpha^{-1}=\gamma$. Then $\alpha$ is bi-Perron, no conjugate of $\alpha$ lies on the unit circle, and $\mu(\alpha)=\alpha$.
\end{lem}

\begin{proof}
Both $\alpha$ and $\alpha^{-1}$ are roots of the monic polynomial $X^2-\gamma X+1$, so they are algebraic integers. Let $z$ be a conjugate of $\alpha$. Then $z+z^{-1}$ is a conjugate of $\gamma$. If it equals $\gamma$, then $z=\alpha^{\pm1}$. Otherwise let $\theta\in\{z,z^{-1}\}$ have $|\theta|\ge1$. Then $|\theta|\le|z+z^{-1}|+|\theta|^{-1}<\gamma-1<\alpha$, so $\alpha^{-1}<|z|<\alpha$. Moreover $2<|z+z^{-1}|\le|\theta|+|\theta|^{-1}$, so $|\theta|>1$ and $|z|\ne1$. In particular $-\alpha^{-1}$ is not a conjugate.
\end{proof}

\begin{lem}\label{lem:fields}
For every number field $\mathbb{K}\subset\R$ there is a bi-Perron number $\alpha$ with $\mu(\alpha)=\alpha$ and $\Q(\alpha+\alpha^{-1})=\mathbb{K}$.
\end{lem}

\begin{proof}
The ring of integers of $\mathbb{K}$ is a full lattice in $\mathbb{K}\otimes\R$, the product of copies of $\R$ and $\C$ indexed by the archimedean places. Hence there is $C\ge0$ such that for any prescribed real numbers $u_v\ge0$, one for each place $v$, some algebraic integer $\gamma$ satisfies $\gamma\ge u_v-C$ at the inclusion $\mathbb{K}\subset\R$ and $\bigl||\gamma|_v-u_v\bigr|\le C$ at every other place $v$. Take $u_v=3C+9$ at the inclusion and $u_v=C+3$ at every other place. Then $\gamma\ge2C+9$, and every embedding $\varphi\colon\mathbb{K}\to\C$ other than the inclusion satisfies $3\le|\varphi(\gamma)|\le2C+3$, so $2<|\varphi(\gamma)|<\gamma-2$.

Only the inclusion sends $\gamma$ to $\gamma$, so $\Q(\gamma)=\mathbb{K}$. Every conjugate of $\gamma$ is $\varphi(\gamma)$ for some embedding $\varphi$. Let $\alpha=(\gamma+\sqrt{\gamma^2-4})/2>1$ and apply Lemma~\ref{lem:trace}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:field}]
Take $\alpha$ from Lemma~\ref{lem:fields}. Theorem~\ref{thm:main} realizes $\mu(\alpha)=\alpha$.
\end{proof}

\section{Cyclic data for Penner's construction}\label{sec:penner}

We turn to Theorem~\ref{thm:penner}. This section builds a pseudo-Anosov map from a combinatorial datum, Section~\ref{sec:palg} finds such a datum for every admissible number, and Section~\ref{sec:conv} proves the converse. The geometric tools are those of Sections~\ref{sec:data} and~\ref{sec:recut}, including the name \emph{lane} for a row or a column.

\subsection{Definitions}

\begin{defn}\label{def:pa2}
A homeomorphism $f$ of a surface $S$ is \emph{pseudo-Anosov with stretch factor $x$} if $x>1$ and $f$ is affine with derivative $\diag(x,x^{-1})$ for some flat structure on $S$, in the sense of Definition~\ref{def:pa}. A real number is a \emph{stretch factor} if it is the stretch factor of some pseudo-Anosov homeomorphism of some surface.
\end{defn}

Unlike Definition~\ref{def:realizes}, this admits tori and nonorientable foliations. The maps we construct live on surfaces of genus at least $2$ and have orientable foliations.

\begin{defn}\label{def:penner}
Let $S$ be a surface. A closed curve is a continuous map $\R/\Z\to S$. It is \emph{essential} if it is injective and not nullhomotopic. Two curves lie in the same \emph{class} if one is freely homotopic to the other or to its reverse. The \emph{intersection number} $i(\gamma,\delta)$ is the least number of crossings of the fixed curve $\delta$ by a curve freely homotopic to $\gamma$.

A \emph{filling pair} consists of two finite families $A$ and $B$ of essential curves such that distinct curves of the same family are disjoint, every $\gamma\in A$ and $\delta\in B$ cross finitely often and exactly $i(\gamma,\delta)$ times, and every component of the complement of the union of all curves is homeomorphic to an open disc. Parallel curves in one family are allowed.

A homeomorphism is a \emph{positive} (respectively \emph{negative}) \emph{Dehn twist} about $\gamma$ if it is the identity outside the interior of an oriented annulus about $\gamma$, whose core lies in the class of $\gamma$ and which contains $\gamma$, and acts there in coordinates $(\theta,t)\in\R/\Z\times[0,1]$ by $(\theta,t)\mapsto(\theta+\tau(t),t)$ for a continuous $\tau$ with $\tau(0)=0$ and $\tau(1)=1$ (respectively $\tau(1)=-1$).

A homeomorphism $f$ \emph{arises from Penner's construction} if there are a filling pair $(A,B)$, one positive Dehn twist about each curve of $A$, one negative Dehn twist about each curve of $B$, and a finite word in the curves containing every curve, such that $f$ is homotopic to the product of the twists along the word.
\end{defn}

For a filling pair let $\Omega$ be the symmetric matrix, indexed by all curves of $A$ and $B$, whose entry at $(\gamma,\delta)$ with $\gamma\in A$ and $\delta\in B$ is $i(\gamma,\delta)$ and whose other entries vanish. For a curve $v$ let $Q_v=I+D_v\Omega$, where $D_v$ is the diagonal matrix with $1$ at $v$ and $0$ elsewhere. Thus $Q_v$ adds $(\Omega w)_v$ to the coordinate $w_v$. The \emph{Penner matrix} of a word $v_1,\dots,v_r$, in which $v_1$ acts first, is $Q_{v_r}\cdots Q_{v_1}$.

\begin{defn}\label{def:cyc}
A \emph{pattern} is a triple $c=(i,j,l)$ with $i,j\in\{1,2\}$ and $l\in\Z_{\ge0}$. If $l=0$ it is a \emph{singleton} and has the single entry $(i,0)$; we then always take $j=1$. If $l>0$ it is a \emph{pair} with entries $(i,0)$ and $(j,l)$ and \emph{delay} $l$. Put $c(x)=\sum_{(r,l')\in c}x^{l'}e_r$, the sum running over the entries of $c$, and for $p\in\R^2$ put $G_c=c(x^{-1})\,(c(x)\cdot p)$.

A \emph{cyclic datum} for $x$ consists of an integer $m\ge3$, a finite set $\mathcal{C}$ of patterns with delays less than $m/2$ containing the singleton $(1,1,0)$ and the pairs $(1,1,1)$, $(2,2,1)$ and $(1,2,1)$, integers $n_c\ge1$ for $c\in\mathcal{C}$, and a vector $p\in\R^2$ with positive entries such that
\begin{equation}\label{eq:penner}
\sum_{c\in\mathcal{C}}n_c\,c(x^{-1})\,(c(x)\cdot p)=(x^m+x^{-m}-2)\,p.
\end{equation}
\end{defn}

In this section write $H(y)=\sum_{c\in\mathcal{C}}n_c\,c(y^{-1})\,c(y)^T$, so that \eqref{eq:penner} reads $H(x)p=(x^m+x^{-m}-2)p$ and $H(y^{-1})=H(y)^T$. The curves attached to a cyclic datum are $a_{i,k}$ and $b_{c,k}$ for $i\in\{1,2\}$, $c\in\mathcal{C}$ and $k\in\Z/m\Z$. The curve $b_{c,k}$ crosses $a_{r,k+l'}$ once for each entry $(r,l')$ of $c$. The \emph{block} $g_k$ is the word that twists each $b_{c,k}$ exactly $n_c$ times and then each $a_{i,k}$ once, and the \emph{full word} is $g_0g_1\cdots g_{m-1}$.

\begin{res}\label{thm:cyc}
Let $x>1$ and let a cyclic datum for $x$ with period $m$ be given. Then there are a surface $S$ of genus at least $2$ and a homeomorphism $f$ of $S$ that is pseudo-Anosov with orientable foliations and stretch factor $x$, such that $f^m$ arises from Penner's construction.
\end{res}

\subsection{The surface}

\begin{lem}\label{lem:csurf}
For every cyclic datum there is a gluing with rows $a_{i,k}$, columns $b_{c,k}$ and one cell for each crossing, whose surface $S$ has genus at least $2$. The core curves form a filling pair with the prescribed intersection numbers. Shifting $k$ by one induces an orientation-preserving homeomorphism $\tau$ of $S$ of order $m$. Distinct rows lie in distinct classes, and so do columns with different sets of neighbors.
\end{lem}

\begin{proof}
The intersection graph is connected, since the pairs $(i,i,1)$ join consecutive curves $a_{i,k}$ and the pair $(1,2,1)$ joins the two types. Order the cells along each row and column by a rule independent of $k$ and apply Lemma~\ref{lem:realize}. The shift preserves these orders.

Use the core curves and dual maps from the proof of Proposition~\ref{prop:cover}. The winding number of a loop under the dual map of a lane is at most the number of times the loop crosses the core curve of that lane, and the core curve of a transverse lane winds exactly once per shared cell. Hence the core curves are essential, are in minimal position, and realize the prescribed intersection numbers. Two curves of one family with different intersection numbers against a third lie in distinct classes. The components of the complement of the core curves are the open stars of the vertices, which are discs. The shear of a whole lane by one turn, $(s,t)\mapsto(s+Nt,t)$ in the coordinates used in the proof of Proposition~\ref{prop:recut}, is a Dehn twist about its core curve, positive for rows and negative for columns.

Distinct rows $a_{i,k}$ have distinct sets of neighbors among the columns belonging to the pairs $(i,i,1)$. For the genus take $c=(1,1,1)$. The column $b_{c,0}$ crosses $a_{1,0}$ and $a_{1,1}$, and $b_{c,1}$ crosses $a_{1,1}$ but not $a_{1,0}$, because $m\ge3$. The winding matrix of these four core curves under their dual maps is block diagonal with two triangular $2\times2$ blocks of determinant $1$.
\end{proof}

\subsection{Two eigenvectors}

For a sign $\epsilon=\pm1$ let $s$ twists about $v$ act on a vector $w$ indexed by the curves by adding $\epsilon s\,(\Omega w)_v$ to $w_v$. For $\epsilon=1$ this is the action of the Penner matrix.

\begin{lem}\label{lem:ceig}
Let $x>1$ and fix a cyclic datum for $x$. Let either $(y,\epsilon,q)=(x,1,p)$ or $(y,\epsilon)=(x^{-1},-1)$ with $q$ as below. For $0\le k<m$ put
\[
w(a_{i,k})=y^kq_i,\qquad w(b_{c,k})=y^k\beta_c,\qquad \beta_c=\frac{\epsilon\,n_c\,(c(y)\cdot q)}{y^m-1}.
\]
Then $w$ has positive entries, the full word acting with sign $\epsilon$ multiplies $w$ by $y^m$, and after the block $g_0$ the value at the curve shifted by one is $y$ times the original value.
\end{lem}

\begin{proof}
The off-diagonal entries of $H=H(x)$ are positive because of the pair $(1,2,1)$. In the second case take $q=(H_{21}p_1,H_{12}p_2)$; as in Lemma~\ref{lem:eig}, $H(x^{-1})q=H^Tq=(x^m+x^{-m}-2)q$. In both cases $\epsilon(y^m-1)>0$, so $w$ is positive.

We claim that after the blocks $g_0,\dots,g_{r-1}$ the curves at positions less than $r$ carry $y^m$ times their initial value and the others their initial value. Equivalently, the curve at position $j\bmod m$ carries $y^j$ times its profile $q_i$ or $\beta_c$, for the representative $r\le j<r+m$. In block $g_r$, the neighbors $a_{i,r+l'}$ of $b_{c,r}$ contribute $y^r\,c(y)\cdot q$ in total, and $y^r\beta_c+\epsilon n_cy^r\,c(y)\cdot q=y^{m+r}\beta_c$. Afterwards the neighbor $b_{c,r-l'}$ of $a_{i,r}$ carries $y^{m+r-l'}\beta_c$, so the increment of $a_{i,r}$ is
\[
\epsilon\sum y^{m+r-l'}\beta_c=\frac{y^{m+r}}{y^m-1}\,(H(y)q)_i=y^r(y^m-1)\,q_i,
\]
the sum running over all entries $(i,l')$ of all patterns. This proves the claim, and the cases $r=m$ and $r=1$ give the two assertions.
\end{proof}

Since a positive eigenvector of a nonnegative matrix belongs to its spectral radius, the Penner matrix of the full word has spectral radius $x^m$. The proof of Theorem~\ref{thm:cyc} does not need this.

\subsection{The map}

\begin{proof}[Proof of Theorem~\ref{thm:cyc}]
Let $w$ and $\ell$ be the vectors of Lemma~\ref{lem:ceig} for $y=x$ and $y=x^{-1}$. To a pair of positive vectors $(\ell,w)$ attach the shape with $\ex(b)=(\ell_b,-w_b)$ and $\ey(a)=(\ell_a,w_a)$. It is valid, since $\det(\ex(b),\ey(a))=\ell_bw_a+w_b\ell_a>0$.

Let $\sigma_0$ be the initial shape, $\sigma_1$ the shape after the twists of $g_0$ about the columns, and $\sigma_2$ the shape after all of $g_0$. All three come from positive vectors. For a column $b=b_{c,0}$ the side $\ex(b)$ changes from $(\ell_b,-w_b)$ to $(\ell_b-n_c(\Omega\ell)_b,\,-w_b-n_c(\Omega w)_b)=\ex(b)-n_cV_b$. For a row $a=a_{i,0}$ the side $\ey(a)$ changes from $(\ell_a,w_a)$ to $(\ell_a-(\Omega\ell)_a,\,w_a+(\Omega w)_a)=\ey(a)-V_a$.

In each column the sides along the lane have two positive coordinates and the side crossing it has positive first and negative second coordinate. The same holds in each row after changing the sign of the second coordinate. Lemma~\ref{lem:band} and the construction in the proof of Proposition~\ref{prop:recut} therefore give re-cuttings $h_1$ from $\sigma_0$ to $\sigma_1$ and $h_2$ from $\sigma_1$ to $\sigma_2$. In lane coordinates the map $\Psi$ and the shear $(s,t)\mapsto(s+kNt,t)$, where $k$ is the number of twists, agree on both boundary lines of the strip, and the straight-line interpolation between them descends to a homotopy from $h_1$, respectively $h_2$, to the product of the corresponding shears.

Put $f=\tau^{-1}\circ h_2\circ h_1$. By the last assertion of Lemma~\ref{lem:ceig}, $\diag(x,x^{-1})$ carries the shape $\sigma_2$ of the shifted cell to the shape $\sigma_0$ of the original cell. As in the proof of Theorem~\ref{thm:direct}, $f$ is affine with derivative $\diag(x,x^{-1})$ for the translation structure of $\sigma_0$.

Write $g_k$ also for the product of shears along that block. The shears are equivariant under $\tau$, so $g_k=\tau^kg_0\tau^{-k}$. Hence $(\tau^{-1}g_0)^r=\tau^{-r}g_{r-1}\cdots g_0$, and for $r=m$ this is the product of shears along the full word, which contains every curve. Since $f$ is homotopic to $\tau^{-1}g_0$, the power $f^m$ arises from Penner's construction.
\end{proof}

\section{Solving the eigenvector equation for a cyclic datum}\label{sec:palg}

\begin{res}\label{thm:fwd}
Let $\lambda$ be a bi-Perron number with no conjugate on the unit circle. Then there is a cyclic datum for $\mu(\lambda)$.
\end{res}

The proof follows the plan of Sections~\ref{sec:roots}--\ref{sec:descent}. We describe the differences and reuse the notation of those sections with the meanings given here. Fix $\lambda$ as in the theorem and put $\mu=\mu(\lambda)$. By Lemma~\ref{lem:mu}, $\mu$ is bi-Perron and every conjugate $z\ne\mu$ of $\mu$ equals $\mu^{-1}$ or satisfies $\mu^{-1}<|z|<\mu$. No conjugate of $\mu$ lies on the unit circle, because the conjugates of $\lambda^k$ are the $k$-th powers of the conjugates of $\lambda$.

\subsection{Roots and generators}

Let $\Theta$ be the set of conjugates of $\mu$ and their inverses. None lies on the unit circle. Let $\Theta^+=\{\theta\in\Theta:|\theta|>1\}$ and, in this section, $d=|\Theta^+|$. Then $\Theta^+$ is closed under complex conjugation and $1<|\theta|<\mu$ for $\theta\in\Theta^+\setminus\{\mu\}$. Define $\xi$, $\cO$ and symmetry as in Section~\ref{sec:roots}. Bounded subsets of $\cO$ are finite: an element of $\cO$ is the evaluation of a Laurent polynomial $F\in\Z[X^{\pm1}]$ and is determined by the two algebraic integers $F(\mu)$ and $F(\mu^{-1})$ in $\Q(\mu)$, all of whose conjugates are bounded.

For $p\in\cO^2$ and a pattern $c$, evaluate the generator $G_c$ of Definition~\ref{def:cyc} at every root. For a singleton $G_c=p_ie_i$, and for a pair $c=(i,j,l)$
\[
G_c=(p_i+\xi^lp_j)\,e_i+(\xi^{-l}p_i+p_j)\,e_j.
\]
Let $\mathcal{L}$ be the group generated by all $G_c$, and put $T_m=(\xi^m+\xi^{-m}-2)\,p$. For $m\ge1$ we have $T_m=\sum_i\bigl(G_{(i,i,m)}-4G_{(i,1,0)}\bigr)\in\mathcal{L}$. Every $Z\in\mathcal{L}$ satisfies
\[
\sum_ip_i(\theta^{-1})Z_i(\theta)=\sum_ip_i(\theta)Z_i(\theta^{-1})\qquad\text{for all }\theta\in\Theta^+,
\]
since for $Z=G_c$ both sides equal $\bigl(c(\theta^{-1})\cdot p(\theta^{-1})\bigr)\bigl(c(\theta)\cdot p(\theta)\bigr)$.

From now on $p_i(\theta^{-1})=p_i(\theta)$ and $p_1$ vanishes nowhere. Then $Z\in\mathcal{L}$ is determined by its \emph{reduced coordinates} $\bigl(Z_1(\theta),Z_2(\theta),Z_2(\theta^{-1})\bigr)_{\theta\in\Theta^+}\in\C^{3d}$. For fixed $\nu>0$ let $\cN_tZ$ be the vector of reduced coordinates of $Z$, those at $\theta$ multiplied by $\nu\theta^{-t}$. Again $\|\cN_{t+1}Z\|\le\|\cN_tZ\|\le\mu\|\cN_{t+1}Z\|$.

\subsection{The limit system and the eigenvector}

Let $I$ be the set of indices $\tau=(i,j,s)$ with $i,j\in\{1,2\}$ and $0\le s<d$. For $t>d$ the index $\tau$ stands at scale $t$ for the pair $(i,j,t-s)$, and $L_t(\tau)=\cN_tG_{(i,j,t-s)}$. For $v=(v_1,v_2)$ with $v_i\in\C^{\Theta^+}$ let $L_v(\tau)$ be the reduced coordinates of the vector whose values at $\theta$ and $\theta^{-1}$ are $\theta^{-s}v_j(\theta)e_i$ and $\theta^{-s}v_i(\theta)e_j$. Let $y_v$ be the reduced coordinates of the vector equal to $v$ at $\mu^{\pm1}$ and to $0$ elsewhere.

\begin{lem}\label{lem:plim}
\begin{enumerate}
\item $L_t(\tau)\to L_v(\tau)$ as $t\to\infty$, where $v_i(\theta)=\nu p_i(\theta)$.
\item If $v_1$ vanishes nowhere, the columns of $L_v$ span $\C^{3d}$.
\item If a system $L^0$ spans $\C^{3d}$, there are $\kappa_1,\eta>0$ such that for every system $L$ of symmetric columns within $\eta$ of $L^0$, every symmetric $w\in\C^{3d}$ is $Lc$ for some $c\in\R^I$ with $\|c\|\le\kappa_1\|w\|$.
\end{enumerate}
\end{lem}

\begin{proof}
(1) At $\theta$ the scaled generator of $(i,j,t-s)$ is $\theta^{-s}v_je_i+\theta^{-t}(v_ie_i+v_je_j)+\theta^{s-2t}v_ie_j$, and at $\theta^{-1}$ the factors $\theta^{-s}$ and $\theta^{s-2t}$ are exchanged. The last two terms tend to $0$.

(2) By invertibility of the Vandermonde matrix of the numbers $\theta^{-1}$, the function $\theta\mapsto\sum_sc_{(i,j,s)}\theta^{-s}$ can be prescribed for each $(i,j)$. To obtain reduced coordinates $(w_1,w_2,w_3)$, choose it to be $w_3/v_1$ for $(1,2)$, $w_2/v_1$ for $(2,1)$, $(w_1-v_2w_3/v_1)/v_1$ for $(1,1)$ and $0$ for $(2,2)$.

(3) This is the argument of Lemma~\ref{lem:persist}, followed by taking real parts.
\end{proof}

\begin{lem}\label{lem:pchoose}
For some $n\ge0$ the vector $p=\bigl(\lceil\mu^n\rceil,\ 2(\xi^n+\xi^{-n})-\lceil\mu^n\rceil\bigr)$ and $\nu=\mu^{-n}$ have the following properties, with $v_i(\theta)=\nu p_i(\theta)$: $v_1$ vanishes nowhere, $v_1(\mu)$ and $v_2(\mu)$ are positive, and $L_vc=y_v$ for some $c\in\R^I$ with $c_\tau\ge\delta=1/(4d)$ for all $\tau$.
\end{lem}

\begin{proof}
Let $\mathbf{1}_\mu$ be the indicator function of $\mu$ on $\Theta^+$, let $\hat v=(1,\,2\cdot\mathbf{1}_\mu-1)$, and put $\hat c_{(i,j,s)}=\mu^s/(2d)$. Every coordinate of $L_{\hat v}\hat c$ at $\theta$ equals $\bigl(\sum_{s<d}\frac{(\mu/\theta)^s}{2d}\bigr)(\hat v_1+\hat v_2)(\theta)$. This is $1$ at $\theta=\mu$ and $0$ elsewhere, so $L_{\hat v}\hat c=y_{\hat v}$.

As $n\to\infty$ we have $\mu^{-n}\lceil\mu^n\rceil\to1$ and $\mu^{-n}(\theta^n+\theta^{-n})\to\mathbf{1}_\mu(\theta)$, so $v\to\hat v$. The residual $y_v-L_v\hat c$ therefore tends to $0$. For large $n$, Lemma~\ref{lem:plim}(3) applied to $L_{\hat v}$ expresses the residual as $L_ve$ with $\|e\|\le\delta$. Take $c=\hat c+e$; each $\hat c_\tau$ is at least $2\delta$.
\end{proof}

\subsection{Rounding}

Fix $p$, $\nu$, $v$ and $c$ as in Lemma~\ref{lem:pchoose}. By Lemma~\ref{lem:plim} there are $t_0>d$ and $\kappa_1>0$ such that for $t\ge t_0$ every symmetric $w$ is $L_tc'$ with $\|c'\|\le\kappa_1\|w\|$. Put $t_k=t_0+k$. Let $\varrho$ bound $\|L_{t_k}(\tau)\|$ for all $k$ and $\tau$, and put $\widehat{\cN}_k=\cN_{t_k}$ and $\varrho_0=|I|\varrho$. Combinations $f$ of patterns, their values $[f]$ and the combinations $f_k(z)$ are defined as in Section~\ref{sec:descent}. Rounding again costs at most $\varrho_0$.

\begin{proof}[Proof of Theorem~\ref{thm:fwd}]
The set $F=\{Z\in\mathcal{L}:\|\widehat{\cN}_0Z\|\le\mu\varrho_0\}$ is finite, because the omitted coordinates $Z_1(\theta^{-1})$ are bounded in terms of the others. Choose a combination $f_Z$ with $[f_Z]=Z$ for each $Z\in F$, let $\mathcal{B}_0$ consist of the four patterns required in Definition~\ref{def:cyc} and the supports of all $f_Z$, let $N_0=\sum_{Z\in F}\sum_{c\in\mathcal{B}_0}|f_Z(c)|$, and let $b_0$ equal $N_0+1$ on $\mathcal{B}_0$.

Choose an integer $N_1\ge\kappa_1\mu\varrho_0+1$ and put $r_k=b_0+\sum_{1\le k'\le k}f_{k'}(N_1+1,\dots,N_1+1)$. As in Lemma~\ref{lem:descend}, for every $Z\in\mathcal{L}$ with $\|\widehat{\cN}_kZ\|\le\mu\varrho_0$ there is a combination $f$ with $[f]=Z+[r_k]$ that is nonnegative, positive on the four required patterns, and supported on $\mathcal{B}_0$ and the patterns of the scales $t_{k'}$ with $k'\le k$. For $k=0$ take $f=f_Z+b_0$.

Let $a=t_0+2\max\{l:(i,j,l)\in\mathcal{B}_0\}+3$, $m_k=t_k+k+a$ and $D_k=\mu^{k+a}$. At $\theta$ the factor in front of $v$ in $D_k^{-1}\widehat{\cN}_kT_{m_k}$ is
\[
(\theta/\mu)^{k+a}+\mu^{-(k+a)}\theta^{-t_k}\bigl(\theta^{-m_k}-2\bigr),
\]
so $D_k^{-1}\widehat{\cN}_kT_{m_k}\to y_v$. Since $\|\widehat{\cN}_k[r_k]\|=O(k+1)$, the difference
\[
D_k^{-1}\widehat{\cN}_k\bigl(T_{m_k}-[r_k]\bigr)-L_{t_k}c
\]
tends to $0$. For large $k$ it equals $L_{t_k}e$ with $\|e\|\le\delta/2$, and $D_k\delta\ge2$. Then every coordinate of $u=D_k(c+e)$ is at least $1$. Let $\tilde u$ be its rounding and apply the previous paragraph to $T_{m_k}-[r_k]-[f_k(\tilde u)]$. The combination $n=f+f_k(\tilde u)$ satisfies $[n]=T_{m_k}$.

Take $m=m_k$, let $\mathcal{C}$ be the support of $n$, and use the counts $n_c$ and the vector $(p_1(\mu),p_2(\mu))$. Every delay in $\mathcal{B}_0$ is less than $a/2$ and every other delay is at most $t_k<m/2$, since $a>t_0$. Also $m\ge3$. Evaluating at $\mu$ gives \eqref{eq:penner}.
\end{proof}

\section{The obstruction for Penner's construction}\label{sec:conv}

This section proves the implication in Theorem~\ref{thm:penner}(1) due to Shin and Strenner \cite{SS}. Most of the formal work goes into identifying the stretch factor of an arbitrary map arising from Penner's construction with the spectral radius of its Penner matrix. We only outline that part.

\subsection{The algebraic obstruction}

\begin{lem}[Shin--Strenner {\cite[Proposition~2.3, Corollary~2.5]{SS}}]\label{lem:ss}
Let $\Omega$ be a symmetric matrix with entries in $\Z_{\ge0}$ and zero diagonal, and let $\rho>1$ be an eigenvalue of the Penner matrix $M$ of some word. Then no conjugate of $\rho$ lies on the unit circle.
\end{lem}

\begin{proof}
For a complex vector $y$ put $h(y)=\operatorname{Re}(y^*\Omega y)$. Since $\Omega$ is symmetric with zero diagonal, $h(Q_vy)=h(y)+2|(\Omega y)_v|^2$ \cite[Proposition~2.1]{SS}. Hence $h(My)\ge h(y)$, with equality only if every factor leaves the vector unchanged \cite[Corollary~2.2]{SS}. If $My=zy$ with $y\ne0$ and $|z|=1$, then $h(My)=|z|^2h(y)=h(y)$, so $My=y$ and $z=1$.

The minimal polynomial of $\rho$ divides the characteristic polynomial of $M$, so every conjugate $z$ of $\rho$ is an eigenvalue of $M$. If $|z|=1$, then $z=1$ and hence $\rho=1$, a contradiction.
\end{proof}

\subsection{Fathi's theorem}

\begin{res}[Fathi {\cite{Fa}}]\label{thm:fathi}
Let $f$ be a pseudo-Anosov homeomorphism with stretch factor $\lambda$ that arises from Penner's construction through a filling pair $(A,B)$ and a word. Then $A$ and $B$ are nonempty, the intersection graph is connected, and $\lambda$ is the spectral radius of the Penner matrix of the word.
\end{res}

The proof passes through Fathi's model: a gluing in the sense of Definition~\ref{def:gluing}, except that sides may also be glued by half turns and at least four corners meet at every vertex. For a homeomorphism $g$ and a loop $\gamma$ let $I_n(\gamma)=\sum_v i(g^n\gamma,v)$, the sum running over the core curves $v$ of the model.

\begin{proof}[Outline of the proof]
\emph{Normal form.} Let $S$ carry the given filling pair and twists. Every curve of the pair is crossed by another and the intersection graph is connected. Minimal position forces the crossings to be transverse and excludes bigons. Filling each complementary disc with prescribed boundary, by the Schoenflies theorem, and assembling the pieces gives a realization on $S$ of such a model, with one cell per crossing and with core curves in the classes of the given curves. Each given twist is homotopic to the shear of the corresponding lane. To see this, consider the universal cover of $S$, which each lifted annulus separates. Two twists whose lifted annuli separate the cover in the same way far away act in the same way on the deck group and are therefore homotopic. The comparison uses that the deck transformation of a core curve has infinite order and generates a root-closed cyclic group.

\emph{Growth.} Let $M$ be the Penner matrix and $g$ the product of shears along the word. As every curve occurs, $M\ge I+\Omega$ entrywise, so $M$ is primitive and has a positive eigenvector for its spectral radius $\rho>1$ \cite[Proposition~5.3]{Fa}. On vectors of intersection numbers a twist about $v$ acts by $Q_v^T$ \cite[Lemma~5.1]{Fa}, and $\Omega$ intertwines the two actions. Every loop is homotopic to a closed walk on the edges of the cells, and shears act on walks by a substitution, which shows $I_n(\gamma)=O(\rho^n)$ for every loop $\gamma$. For the lower bound one uses a covering of this graph modelled on the Bass--Serre tree of the splitting along the rows. Walks of a certain positive kind follow geodesics in the tree, and along any path the depth in the tree grows by at most the number of crossings. Such walks therefore realize the intersection numbers with the core curves of the rows. Applied to the iterates of one core curve, this gives $I_n(\gamma)\ge c\rho^n$ for some $c>0$ and all large $n$.

\emph{Comparison.} Both inequalities compare pseudometrics on the universal cover: the $\ell^1$ metric of the flat structure of $f$ and a weighted distance along the lifted edges of the model. A lift of $f$ stretches the flat metric by at most $\lambda$. The distance along the edges is coarsely dominated by the flat metric and bounds the number of crossings, so $I_n(\gamma)=O(\lambda^n)$ for every loop, and $\rho\le\lambda$.

Conversely, with weights taken from a positive eigenvector, a lift of $g$ stretches the distance along the edges by at most a factor $\rho$ up to an additive constant. Lifts of $f$ and $g$ can be chosen at bounded distance. It therefore suffices to find two points whose flat distance after $n$ iterates of the lift of $f$ is at least $c\lambda^n-C$, and for this it suffices that horizontal segments in the cover are coarsely geodesic. To prove that, cut the flat structure into finitely many rectangles. Replacing the lengths of the pieces of sides along which they meet by balanced positive integers gives a grid of unit cells of the same combinatorial type. Its Bass--Serre tree labels the lifted rectangles. A horizontal segment advances steadily in this tree, and depth in the tree is coarsely Lipschitz for the flat metric.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:penner}]
Suppose no conjugate of $\lambda$ lies on the unit circle. Theorem~\ref{thm:fwd} gives a cyclic datum for $\mu=\mu(\lambda)$ with some period $m$, and Theorem~\ref{thm:cyc} gives $S$ and $f$ as in (2). Write $\mu=\lambda^e$ with $e\in\{1,2\}$. Then $f^m$ is pseudo-Anosov with stretch factor $\mu^m=\lambda^{em}$ and arises from Penner's construction, which gives one direction of (1).

Conversely, let $f$ be pseudo-Anosov with stretch factor $\lambda^k$ and arise from Penner's construction. By Theorem~\ref{thm:fathi} and Lemma~\ref{lem:ss}, no conjugate of $\lambda^k$ lies on the unit circle. If $z$ is a conjugate of $\lambda$, then $z^k$ is a conjugate of $\lambda^k$, so $|z|\ne1$.
\end{proof}

\begin{rem}\label{rem:pankau}
The second formalization \cite{RepoP} also combines Theorem~\ref{thm:penner} with the theorem of Liechti and Pankau \cite[Theorem~1]{LP}. It proves again that every bi-Perron number whose conjugates all lie in $\R\cup S^1$ has a power that is a stretch factor, and concludes that this holds for every bi-Perron number of odd degree or of degree at most $6$. That argument embeds $\Q(\lambda^2+\lambda^{-2})$ isometrically for the trace form in a Euclidean space of four times the dimension, by writing the coefficients of a diagonalization of the form as sums of four rational squares, and then carries out Thurston's construction. The same formalization derives the conclusion of Corollary~\ref{cor:field}, without the conditions on genus and orientability, from Theorem~\ref{thm:penner}. Both statements are covered by Theorem~\ref{thm:main}.
\end{rem}

\section{Vanishing invariants and Perron--Frobenius degrees}\label{sec:further}

Both corollaries in this section are proved by exhibiting a bi-Perron number $\alpha$ with no conjugate on the unit circle and $\mu(\alpha)=\alpha$, and applying Theorems~\ref{thm:fwd} and~\ref{thm:cyc}.

\subsection{The Sah--Arnoux--Fathi invariant}

\begin{defn}\label{def:saf}
Let $\sigma$ be a valid shape on a gluing and $\pi\colon\R^2\to\R$ a linear form. For a polygon with vertices $P_0,\dots,P_{r-1}$ in cyclic order put $J_\pi(P)=\sum_i\pi(P_i)\wedge\pi(P_{i+1})$ in $\textstyle\bigwedge^2_\Q\R$, the projection under $\pi$ of the $J$ invariant of Kenyon and Smillie \cite[\S2.2]{CSc}. The \emph{Sah--Arnoux--Fathi invariant} of the foliation measured by $\pi$ is the sum $\mathrm{SAF}_\pi(\sigma)$ of $J_\pi$ over the cells of the gluing, each taken as the parallelogram with vertices $0$, $\ex(b)$, $\ex(b)+\ey(a)$, $\ey(a)$ \cite[\S2]{CSm}.
\end{defn}

Corollary~\ref{cor:saf} asserts that for one gluing and one valid shape inducing the translation structure, up to a fixed linear change of coordinates of positive determinant, $\mathrm{SAF}_\pi(\sigma)=0$ for both coordinate forms $\pi$. For a fixed gluing $\mathrm{SAF}_\pi(\sigma)$ depends only on the values of $\pi$ on the circumferences of the lanes. On Veech's suspension polygon of an interval exchange the same construction gives, up to sign, the usual invariant of the interval exchange. In general the value does not depend on the choice of decomposition \cite[\S2]{CSm}. \outside

Let $e_\pi$ be the vector with $e_\pi(a)=\pi(\ey(a))$ and $e_\pi(b)=\pi(\ex(b))$, and let $J=\bigl(\begin{smallmatrix}0&\Omega_0\\-\Omega_0^T&0\end{smallmatrix}\bigr)$, where $\Omega_0$ counts the cells shared by rows and columns. For a rational matrix $J$ and a real vector $v$ put $\langle v,v'\rangle_J=\sum_{i,j}J_{ij}\,v_i\wedge v'_j$. One cell contributes $2\,\pi(\ex(b))\wedge\pi(\ey(a))$, so $\mathrm{SAF}_\pi(\sigma)=-\langle e_\pi,e_\pi\rangle_J$.

\begin{lem}[compare {\cite[Lemma~2.1]{St18}}]\label{lem:saf}
Let $A$ and $J$ be rational square matrices with $A^TJA=J$, and let $Av=cv$ for a real vector $v$ and a nonzero algebraic number $c$ that is not conjugate to $c^{-1}$. Then $\langle v,v\rangle_J=0$.
\end{lem}

\begin{proof}
Let $q(X)=\sum_{k\le n}q_kX^k$ be the minimal polynomial of $c^{-1}$, of degree $n$, so that $q(c)\ne0$. For any $\Q$-bilinear map $W$ on $\R$ put $W_J(u,w)=\sum_{i,j}J_{ij}W(u_i,w_j)$. Then $W_J(Au,Aw)=W_J(u,w)$, and
\begin{align*}
W_J(q(c)v,c^nv)&=\sum_kq_kW_J(A^kv,A^nv)=\sum_kq_kW_J(v,A^{n-k}v)\\
&=W_J\bigl(v,c^nq(c^{-1})v\bigr)=0.
\end{align*}
With $W(s,s')=(q(c)^{-1}s)\wedge(c^{-n}s')$ the left side is $\langle v,v\rangle_J$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:saf}]
The construction behind Dirichlet's unit theorem gives a unit of $\mathbb{K}$ of modulus less than $1$ at every archimedean place other than that of the inclusion $\mathbb{K}\subset\R$. Let $\alpha$ be its square. Then $\alpha>0$, $|\varphi(\alpha)|<1$ for every other embedding $\varphi\colon\mathbb{K}\to\C$, and $\prod_\varphi|\varphi(\alpha)|=1$. There are at least two other embeddings, so $\alpha\,|\varphi(\alpha)|>1$ for each of them. Hence $\alpha>1$ and $\alpha^{-1}<|z|<1$ for every conjugate $z\ne\alpha$. In particular $\alpha$ is bi-Perron with no conjugate on the unit circle, $\mu(\alpha)=\alpha$, and $\Q(\alpha)=\mathbb{K}$. An embedding of $\Q(\alpha)$ fixing $\alpha+\alpha^{-1}$ sends $\alpha$ to $\alpha$ or $\alpha^{-1}$, and $\alpha^{-1}$ is not a conjugate, so $\Q(\alpha+\alpha^{-1})=\Q(\alpha)$ \cite[Lemma~2.2]{St18}.

Take the surface, the shape $\sigma_0$ and the map $f$ from the proof of Theorem~\ref{thm:cyc} for a cyclic datum for $\alpha$ of period $m$. Each factor $Q_v$ preserves $J$, because the two cross terms cancel, and so does every Penner matrix. For the first coordinate form $e_\pi=\ell$, an eigenvector with eigenvalue $\alpha^m$ of the Penner matrix of the reversed full word. For the second, $e_\pi$ is $w$ with signs changed on the columns, an eigenvector with eigenvalue $\alpha^{-m}$ of the same matrix, since changing these signs conjugates $Q_v$ to $Q_v^{-1}$. If $\alpha^{-m}$ were conjugate to $\alpha^m$, it would be $z^m$ for a conjugate $z$ of $\alpha$ with $|z|=\alpha^{-1}$, which is impossible. Lemma~\ref{lem:saf} shows that both invariants vanish.
\end{proof}

\subsection{Perron--Frobenius degrees}

A square matrix with entries in $\Z_{\ge0}$ is \emph{aperiodic} if some positive power has all entries positive. Its \emph{spectral radius} is a real eigenvalue of largest modulus.

\begin{lem}[Variant of {\cite[Theorem~1.1]{Ya}}]\label{lem:pf}
Let $\rho>0$ be algebraic, let $z$ be a conjugate of $\rho$ with $\operatorname{Im}z>0$, and let $\eta>0$ satisfy $\rho-\operatorname{Re}z\le\eta\operatorname{Im}z$. Then every aperiodic $n\times n$ matrix $M$ with entries in $\Z_{\ge0}$ and spectral radius $\rho$ satisfies $3\le4\eta n$.
\end{lem}

\begin{proof}
The eigenspace of $M$ for $\rho$ is a line spanned by a positive vector $v$. We may take $v$ with entries in $\Q(\rho)$. Let $u$ be its image under the embedding sending $\rho$ to $z$. The points $P_i=u_i/v_i$ are nonzero, and for $t=z/\rho$ each $tP_i$ is the convex combination of the $P_j$ with weights $M_{ij}v_j/(\rho v_i)$.

Call $P_i$ \emph{supported} if there is $\tau\in\R$ with $\operatorname{Re}(P_j/P_i)-1\le\tau\operatorname{Im}(P_j/P_i)$ for all $j$. A point of largest modulus is supported. Given a supported $P_i$, put $r_j=P_j/P_i$ and choose $j$ maximizing $s=(\operatorname{Re}r_j-1)/\operatorname{Im}r_j$ among those with $\operatorname{Im}r_j>0$. Then $\operatorname{Re}r_k-1\le s\operatorname{Im}r_k$ for all $k$, so the same line supports $P_j$, and $\operatorname{Re}t-1\le s\operatorname{Im}t$. Thus $s\ge-\eta$ and $\operatorname{Re}r_j+\eta\operatorname{Im}r_j\ge1$. Iterating gives a closed walk of $l\le n$ steps.

For each ratio $r$ along the walk let $\phi=\arg r\in(0,\pi)$ and $g=\cos\phi+\eta\sin\phi$. From $|r|g\ge1$ we get $\log|r|\ge1-g$. Since $1-\cos\phi=2\sin^2(\phi/2)\ge\phi^2/8$ and $\sin\phi\le\phi$,
\[
\log|r|\ge\phi^2/8-\eta\phi\ge\eta\phi-8\eta^2.
\]
Summing over the walk, the logarithms cancel and the angles add up to a positive multiple of $2\pi$, which exceeds $6$. Hence $6\le8\eta l\le8\eta n$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:pf}]
Let $N$ be given, $m=10(N+1)$, $a=100m^3$, $b=100m^2$, $c=a+100m$, and $h(y)=(y-c)\bigl((y-a)^2+b^2\bigr)-1$, a monic form of the cubic used by Yazdi \cite{Ya}.

Since $h(c)=-1<0<h(c+1)$, there is a real root $w\in(c,c+1)$. With $\delta=w-c$ the other roots are $u\pm iv$, where $u=a-\delta/2$, $u^2+v^2=a^2+b^2+\delta(w-2a)\le a^2+b^2+1<(c-2)^2$ and $v^2=b^2+\delta(c-a)+\frac34\delta^2\ge b^2$. So $h$ has no integer root and is irreducible. Let $\alpha>1$ solve $\alpha+\alpha^{-1}=w$. Since $2<|u+iv|<w-2$, Lemma~\ref{lem:trace} shows that $\alpha$ is bi-Perron with no conjugate on the unit circle and $\mu(\alpha)=\alpha$.

The degree of $\alpha$ is $3$ or $6$. If it were $3$, then $\alpha\in\Q(w)$, and taking norms in $(\alpha-\alpha^{-1})^2=(2-w)(-2-w)$ would show that $h(2)h(-2)$ is a square. But $5$ divides $a,b,c$, so $h(2)h(-2)\equiv7\cdot(-9)\equiv2\pmod5$, which is not a square. Hence $\alpha$ has degree $6$, and every root of $X^3h(X+X^{-1})$ is a conjugate.

Let $z$ be the root of $z+z^{-1}=u+iv$ with $|z|\ge1$. Since $|z^{-1}|\le1$, we have $\operatorname{Im}z\ge b-1$ and $\alpha-\operatorname{Re}z\le c-a+3$. For $\eta=1/(2(N+1))$ we have $c-a+3\le\eta(b-1)$ and $4\eta N<3$, so Lemma~\ref{lem:pf} excludes every matrix of size at most $N$. Theorems~\ref{thm:fwd} and~\ref{thm:cyc} realize $\alpha$.
\end{proof}

\section{Limits}\label{sec:limits}

\begin{itemize}
\item \emph{Squaring.} When $-\lambda^{-1}$ is conjugate to $\lambda$, Theorems~\ref{thm:main} and~\ref{thm:penner} realize only $\lambda^2$ or powers of it. The form of the conjecture without powers remains open in that case; see Section~\ref{sec:variants} for the known obstruction.
\item \emph{Orientation and surfaces.} All maps constructed here preserve orientation and live on closed orientable surfaces. We say nothing about orientation-reversing maps or about surfaces with boundary.
\item \emph{Size.} In Proposition~\ref{prop:integral} the counts at the top scale are of order $\mu^{k+a}$, roughly $\mu^{m/2}$, and every crossing is a cell of $S$. The genus is therefore enormous. The integer $m$ grows when some root off the unit circle has modulus close to $1$ or to $\mu$. The twist counts in the proof of Theorem~\ref{thm:fwd} are of the same order. \outside\ We give no bound on the genus in either construction.
\item \emph{Fixed surfaces.} The surface depends on $\lambda$. The results say nothing about which stretch factors occur on a fixed surface or in fixed genus, where restrictions are known \cite{BRW19}; see also \cite[Theorem~A]{BCK} on symplectic matrices that do not come from maps with orientable foliations.
\item \emph{Mapping classes.} Theorem~\ref{thm:penner} concerns stretch factors only. It does not decide whether a given mapping class has a power arising from Penner's construction \cite[Question~1.1]{SS}.
\end{itemize}

\appendix
\section{Correspondence with the Lean formalizations}\label{sec:app}

The results are proved in two Lean~4 formalizations, available at the commits cited in \cite{RepoF} and \cite{RepoP}. The first, for Theorem~\ref{thm:main} and Corollaries~\ref{cor:fried}--\ref{cor:field}, has 17,222 lines in 83 files. The second, for Theorem~\ref{thm:penner}, Corollaries~\ref{cor:saf} and~\ref{cor:pf} and Remark~\ref{rem:pankau}, has 55,019 lines in 192 files. Both use Lean v4.36.0 and Mathlib at commit \texttt{fc4f59e577feb1a49566\allowbreak{}71bc04ac18aaaf8cd842}. The second also uses the library TauCeti at commit \texttt{d91980bdc255e6e50506\allowbreak{}be147ad9bcb88eb9fcc0}, for universal covers, the Schoenflies theorem, invariance of domain and collars. The two share their basic definitions and part of the supporting code.

In each formalization the file \lean{Challenge.\allowbreak{}lean} contains the definitions and the statements of the main results and imports only Mathlib. The proofs are in \lean{Solution.\allowbreak{}lean} and in the modules under \lean{Fried}. The tool \lean{lake comparator} checks that the proofs establish the stated theorems and depend on no axioms other than \lean{propext}, \lean{Quot.\allowbreak{}sound} and \lean{Classical.\allowbreak{}choice}. This check was run for both on 31 December 2026, replaying the proofs through Lean's kernel and the independent kernel con-ron. The ancillary files of this paper contain the Lean sources of the first formalization and the file \lean{Challenge.\allowbreak{}lean} of the second. Modules named \lean{Sanity} test the definitions on examples, and \lean{Full.\allowbreak{}Variants} treats the variants of Section~\ref{sec:variants}. These modules are built with the projects and lie outside the comparison. Labels in comments of the Lean code refer to earlier accounts.

Tables~\ref{tab:lean1}--\ref{tab:lean3} list, for each numbered statement and equation, Lean declarations that express or prove it. All names begin with \lean{Fried.}, which is omitted, and in Table~\ref{tab:lean3} the prefix \lean{Core.\allowbreak{}Build.} is omitted as well. All files except \lean{Solution.\allowbreak{}lean} lie in the directory \lean{Fried}. The ancillary file \lean{correspondence.\allowbreak{}csv} gives the full names, line numbers and commits, further declarations, and entries for several unnumbered statements. In that file, \emph{direct} means that the declaration states the same fact, \emph{weakening} that the paper states less than the declaration, \emph{composition} that the fact follows from the listed declarations by elementary steps, \emph{cited} that it rests on the literature, and \emph{none} that it has no formal counterpart.

The formal statements differ from those in the text in the following respects.

\emph{Indices.} The types $1$ and $2$ are the two Boolean values in Lean. The shift of the surface is written $\sigma$ in the second formalization.

\emph{Descent.} The descent over scales is carried out in Lean for an abstract family of generators and normalizations. In the second formalization the scales are counted from a fixed offset, and the period $m$ is written as twice the top index plus fixed offsets. The constant $\delta$ of Lemma~\ref{lem:pchoose} is the one used inside the formal proof, whose statement asserts only that some $\delta>0$ exists.

\emph{Cyclic data.} Lean admits two encodings of each singleton. The proof of Theorem~\ref{thm:fwd} merges them, as Definition~\ref{def:cyc} does, so that distinct columns have distinct sets of neighbors. The curves of the maps built from Theorem~\ref{thm:cyc} therefore lie in pairwise distinct classes, although Definition~\ref{def:penner} allows parallel curves, which Penner excludes \cite[Theorem~3.1]{Pe88}.

\emph{Homotopy.} Definition~\ref{def:penner} compares maps and curves up to homotopy, as Fathi does \cite[p.~468]{Fa}, where other authors speak of isotopy. The intersection number is minimized over the class of one curve with the other held fixed.

\emph{Fathi's theorem.} The declaration \lean{PennerStretch} asserts only the existence of some filling pair and word on $S$ whose Penner matrix has spectral radius $\lambda$. Its proof establishes the statement of Theorem~\ref{thm:fathi} for the given pair and word, by combining the three steps outlined in Section~\ref{sec:conv}.

\emph{The Sah--Arnoux--Fathi invariant.} Corollary~\ref{cor:saf} concerns the invariant computed from one decomposition into parallelograms. A separate formal statement records the same conclusion without the invariant, for a pseudo-Anosov map with orientable foliations.

\emph{Perron--Frobenius degrees.} Corollary~\ref{cor:pf} is formally an existence statement. Membership of $\alpha$ in Yazdi's family is not part of it.

The comparison of affine maps with measured foliations in Section~\ref{sec:fol}, the deductions from Fried's and Yazdi's work marked in the introduction, and the remarks on the literature are not formalized and are not used in the proofs.

\clearpage
\begin{table}[p]
\caption{Statements of Sections~\ref{sec:intro}--\ref{sec:recut} and declarations in \cite{RepoF}.}\label{tab:lean1}
\centering\footnotesize
\begin{tabular}{@{}lP{0.50\textwidth}P{0.25\textwidth}@{}}
\toprule
Paper & Lean declarations & Files \\
\midrule
Theorem~\ref{thm:main} & \lean{realizes\_\allowbreak{}mu}, \lean{Full.\allowbreak{}Final.\allowbreak{}realizes\_\allowbreak{}mu} & Solution, Full/\allowbreak{}Final/\allowbreak{}Main \\
Corollary~\ref{cor:fried} & \lean{exists\_\allowbreak{}pow\_\allowbreak{}realizes}, \lean{Full.\allowbreak{}Final.\allowbreak{}realizes\_\allowbreak{}pow} & Solution, Full/\allowbreak{}Final/\allowbreak{}Main \\
Corollary~\ref{cor:fried2} & \lean{fried\_\allowbreak{}problem\_\allowbreak{}two}, \lean{Full.\allowbreak{}Final.\allowbreak{}fried\_\allowbreak{}problem\_\allowbreak{}two} & Solution, Full/\allowbreak{}Final/\allowbreak{}Main \\
Corollary~\ref{cor:field} & \lean{exists\_\allowbreak{}realizes\_\allowbreak{}traceField}, \lean{Full.\allowbreak{}Final.\allowbreak{}realizes\_\allowbreak{}traceField} & Solution, Full/\allowbreak{}Final/\allowbreak{}Main \\
\eqref{eq:main} & \lean{Full.\allowbreak{}Datum.\allowbreak{}Solves} & Full/\allowbreak{}Base \\
Lemma~\ref{lem:equiv} & \lean{isBiPerron\_\allowbreak{}iff\_\allowbreak{}fried}, \lean{Core.\allowbreak{}isBiPerron\_\allowbreak{}of\_\allowbreak{}friedCondition}, \lean{Core.\allowbreak{}friedCondition\_\allowbreak{}of\_\allowbreak{}isBiPerron} & Core/\allowbreak{}FriedCondition \\
Definition~\ref{def:biperron} & \lean{IsConj}, \lean{IsBiPerron}, \lean{mu} & Defs/\allowbreak{}Algebra \\
Definition~\ref{def:surface} & \lean{Surface}, \lean{OrientationPreservingAt}, \lean{PreservesOrientation} & Defs/\allowbreak{}Geometry \\
Definition~\ref{def:genus} & \lean{GenusAtLeastTwo} & Defs/\allowbreak{}Geometry \\
Definition~\ref{def:flat} & \lean{FlatStructure}, \lean{IsConePoint}, \lean{FlatStructure.\allowbreak{}IsTranslation} & Defs/\allowbreak{}Geometry \\
Definition~\ref{def:pa} & \lean{FlatStructure.\allowbreak{}IsAffine}, \lean{IsPseudoAnosovOrientable} & Defs/\allowbreak{}Geometry \\
Definition~\ref{def:realizes} & \lean{Realizes} & Defs/\allowbreak{}Statements \\
Definition~\ref{def:datum} & \lean{Full.\allowbreak{}Datum}, \lean{Full.\allowbreak{}Datum.\allowbreak{}Below}, \lean{Full.\allowbreak{}Datum.\allowbreak{}Solves} & Full/\allowbreak{}Base \\
Theorem~\ref{thm:direct} & \lean{Full.\allowbreak{}Final.\allowbreak{}direct}, \lean{Full.\allowbreak{}Final.\allowbreak{}direct\_\allowbreak{}of} & Full/\allowbreak{}Final/\allowbreak{}Main, Full/\allowbreak{}Final/\allowbreak{}Glue \\
Definition~\ref{def:gluing} & \lean{Gluing} & GeoContracts \\
Lemma~\ref{lem:realize} & \lean{Surface.\allowbreak{}surface}, \lean{Surface.\allowbreak{}realization}, \lean{Surface.\allowbreak{}permHomeo} & Surface/\allowbreak{}Realize, Surface/\allowbreak{}Twist \\
Proposition~\ref{prop:cover} & \lean{Full.\allowbreak{}Cover.\allowbreak{}buildFibre}, \lean{Full.\allowbreak{}Cover.\allowbreak{}genus} & Full/\allowbreak{}Cover/\allowbreak{}Main \\
Definition~\ref{def:shape} & \lean{Gluing.\allowbreak{}Shape}, \lean{Gluing.\allowbreak{}Shape.\allowbreak{}Valid}, \lean{Gluing.\allowbreak{}coord} & GeoContracts \\
Lemma~\ref{lem:flat} & \lean{Thurston.\allowbreak{}cellFlat}, \lean{Thurston.\allowbreak{}CellAff.\allowbreak{}step}, \lean{Thurston.\allowbreak{}CellAff.\allowbreak{}chartAff} & Thurston/\allowbreak{}CellFlat, Thurston/\allowbreak{}AffOn \\
Proposition~\ref{prop:shapes} & \lean{Full.\allowbreak{}Homology.\allowbreak{}shapes}, \lean{Full.\allowbreak{}Homology.\allowbreak{}ka}, \lean{Full.\allowbreak{}Homology.\allowbreak{}kb} & Full/\allowbreak{}Homology/\allowbreak{}Main, Full/\allowbreak{}Homology/\allowbreak{}Schedule \\
Lemma~\ref{lem:eig} & \lean{Full.\allowbreak{}Homology.\allowbreak{}eig4} & Full/\allowbreak{}Homology/\allowbreak{}Eigen \\
Lemma~\ref{lem:round} & \lean{Full.\allowbreak{}Homology.\allowbreak{}Eig4.\allowbreak{}ex\_\allowbreak{}succ}, \lean{Full.\allowbreak{}Homology.\allowbreak{}Eig4.\allowbreak{}ey\_\allowbreak{}succ} & Full/\allowbreak{}Homology/\allowbreak{}Main \\
\eqref{eq:round} & \lean{Full.\allowbreak{}Homology.\allowbreak{}side\_\allowbreak{}succ} & Full/\allowbreak{}Homology/\allowbreak{}Main \\
Lemma~\ref{lem:valid} & \lean{Full.\allowbreak{}Homology.\allowbreak{}Eig4.\allowbreak{}valid} & Full/\allowbreak{}Homology/\allowbreak{}Main \\
Lemma~\ref{lem:frame} & \lean{Full.\allowbreak{}Twists.\allowbreak{}exists\_\allowbreak{}frame} & Full/\allowbreak{}Twists/\allowbreak{}Frame \\
Lemma~\ref{lem:band} & \lean{Anosov.\allowbreak{}Chain.\allowbreak{}cut}, \lean{Anosov.\allowbreak{}Chain.\allowbreak{}mem\_\allowbreak{}iff} & Anosov/\allowbreak{}Band \\
Proposition~\ref{prop:recut} & \lean{Full.\allowbreak{}Twists.\allowbreak{}recut}, \lean{Anosov.\allowbreak{}FinAff} & Full/\allowbreak{}Twists/\allowbreak{}Main, Anosov/\allowbreak{}Cells \\
Remark~\ref{rem:torus} & outside the formal proof & none \\
\bottomrule
\end{tabular}
\end{table}
\begin{table}[p]
\caption{Statements of Sections~\ref{sec:roots}--\ref{sec:end} and declarations in \cite{RepoF}.}\label{tab:lean2}
\centering\footnotesize
\begin{tabular}{@{}lP{0.50\textwidth}P{0.25\textwidth}@{}}
\toprule
Paper & Lean declarations & Files \\
\midrule
Theorem~\ref{thm:core} & \lean{Full.\allowbreak{}Final.\allowbreak{}core} & Full/\allowbreak{}Final/\allowbreak{}CoreMain \\
Lemma~\ref{lem:mu} & \lean{Core.\allowbreak{}IsBiPerron.\allowbreak{}mu\_\allowbreak{}conj}, \lean{Core.\allowbreak{}IsBiPerron.\allowbreak{}mu\_\allowbreak{}isBiPerron}, \lean{Core.\allowbreak{}IsBiPerron.\allowbreak{}not\_\allowbreak{}isConj\_\allowbreak{}neg\_\allowbreak{}inv\_\allowbreak{}mu} & Core/\allowbreak{}Conjugates \\
Lemma~\ref{lem:roots} & \lean{Full.\allowbreak{}Roots.\allowbreak{}exists\_\allowbreak{}roots}, \lean{Full.\allowbreak{}Roots}, \lean{Full.\allowbreak{}Roots.\allowbreak{}exists\_\allowbreak{}chi} & Full/\allowbreak{}Roots/\allowbreak{}Build, Full/\allowbreak{}Base, Full/\allowbreak{}Roots/\allowbreak{}Poly \\
Lemma~\ref{lem:good} & \lean{Full.\allowbreak{}Roots.\allowbreak{}good} & Full/\allowbreak{}Roots/\allowbreak{}Good \\
Lemma~\ref{lem:gen} & \lean{Full.\allowbreak{}Span.\allowbreak{}eq\_\allowbreak{}sum\_\allowbreak{}gen}, \lean{Full.\allowbreak{}Span.\allowbreak{}W\_\allowbreak{}gen}, \lean{Full.\allowbreak{}Span.\allowbreak{}sym\_\allowbreak{}gen} & Full/\allowbreak{}Span/\allowbreak{}Main, Full/\allowbreak{}Span/\allowbreak{}Limit \\
Lemma~\ref{lem:limit} & \lean{Full.\allowbreak{}Span.\allowbreak{}exists\_\allowbreak{}limit\_\allowbreak{}bound} & Full/\allowbreak{}Span/\allowbreak{}Limit \\
Lemma~\ref{lem:interp} & \lean{Full.\allowbreak{}Choose.\allowbreak{}solve\_\allowbreak{}ev}, \lean{Full.\allowbreak{}Span.\allowbreak{}exists\_\allowbreak{}cf}, \lean{Full.\allowbreak{}Span.\allowbreak{}exists\_\allowbreak{}comb} & Full/\allowbreak{}Choose/\allowbreak{}Kernel, Full/\allowbreak{}Span/\allowbreak{}Main \\
Lemma~\ref{lem:persist} & \lean{Full.\allowbreak{}Inverse.\allowbreak{}stable\_\allowbreak{}span} & Full/\allowbreak{}Inverse/\allowbreak{}Persist \\
Lemma~\ref{lem:uniform} & \lean{Full.\allowbreak{}Inverse.\allowbreak{}uniform}, \lean{Full.\allowbreak{}Inverse.\allowbreak{}uniform\_\allowbreak{}of\_\allowbreak{}span} & Full/\allowbreak{}Inverse/\allowbreak{}Main, Full/\allowbreak{}Inverse/\allowbreak{}Uniform \\
Lemma~\ref{lem:choose} & \lean{Full.\allowbreak{}Choose.\allowbreak{}choose} & Full/\allowbreak{}Choose/\allowbreak{}Main \\
Lemma~\ref{lem:descend} & \lean{Full.\allowbreak{}Descent.\allowbreak{}descend}, \lean{Full.\allowbreak{}Descent.\allowbreak{}bottom}, \lean{Full.\allowbreak{}Assemble.\allowbreak{}finite\_\allowbreak{}lat} & Full/\allowbreak{}Descent/\allowbreak{}Main, Full/\allowbreak{}Descent/\allowbreak{}Basic, Full/\allowbreak{}Assemble/\allowbreak{}Basic \\
Lemma~\ref{lem:top} & \lean{Full.\allowbreak{}Assemble.\allowbreak{}tend\_\allowbreak{}T\_\allowbreak{}sub}, \lean{Full.\allowbreak{}Assemble.\allowbreak{}eventually\_\allowbreak{}pos} & Full/\allowbreak{}Assemble/\allowbreak{}Limit \\
Proposition~\ref{prop:integral} & \lean{Full.\allowbreak{}Assemble.\allowbreak{}integral\_\allowbreak{}closed}, \lean{Full.\allowbreak{}Assemble.\allowbreak{}integral\_\allowbreak{}of}, \lean{Full.\allowbreak{}Assemble.\allowbreak{}datum\_\allowbreak{}of} & Full/\allowbreak{}Assemble/\allowbreak{}Closed, Full/\allowbreak{}Assemble/\allowbreak{}Main \\
Lemma~\ref{lem:trace} & \lean{Fields.\allowbreak{}good\_\allowbreak{}of\_\allowbreak{}trace} & Fields/\allowbreak{}Basic \\
Lemma~\ref{lem:fields} & \lean{Fields.\allowbreak{}fields}, \lean{Fields.\allowbreak{}exists\_\allowbreak{}near} & Fields/\allowbreak{}Main, Fields/\allowbreak{}Embeddings \\
\bottomrule
\end{tabular}
\end{table}
\begin{table}[p]
\caption{Statements on Penner's construction and declarations in \cite{RepoP}.}\label{tab:lean3}
\centering\footnotesize
\begin{tabular}{@{}lP{0.50\textwidth}P{0.25\textwidth}@{}}
\toprule
Paper & Lean declarations & Files \\
\midrule
Theorem~\ref{thm:penner} & \lean{offCircle\_\allowbreak{}iff\_\allowbreak{}pennerPower}, \lean{PennerPower}, \lean{RootOfPenner}, \lean{theoremA\_\allowbreak{}of} & Solution, Defs, Final/\allowbreak{}Assembly \\
Corollary~\ref{cor:saf} & \lean{exists\_\allowbreak{}safZero}, \lean{Fields.\allowbreak{}FlatSAFZero}, \lean{Fields.\allowbreak{}fieldsSAF}, \lean{Fields.\allowbreak{}safVanishes} & Solution, Defs, Fields/\allowbreak{}Main, Fields/\allowbreak{}SAFContract \\
Corollary~\ref{cor:pf} & \lean{exists\_\allowbreak{}pfDegreeGt}, \lean{PFDegreeGt}, \lean{Yazdi.\allowbreak{}yazdi} & Solution, Defs, Yazdi/\allowbreak{}Main \\
Definition~\ref{def:pa2} & \lean{IsPseudoAnosov}, \lean{IsStretchFactor} & Defs \\
Definition~\ref{def:penner} & \lean{FillingPair}, \lean{IsDehnTwist}, \lean{PennerMap}, \lean{ArisesFromPenner} & Defs \\
Definition~\ref{def:cyc} & \lean{CyclicDatum}, \lean{Col}, \lean{gen} & Algebra \\
\eqref{eq:penner} & \lean{CyclicDatum}, \lean{gen} & Algebra \\
Theorem~\ref{thm:cyc} & \lean{Anosov.\allowbreak{}cyclicAnosov}, \lean{Anosov.\allowbreak{}exists\_\allowbreak{}root}, \lean{Anosov.\allowbreak{}shp}, \lean{Anosov.\allowbreak{}Lane.\allowbreak{}Twisted.\allowbreak{}recut} & Anosov/\allowbreak{}Main, Anosov/\allowbreak{}Multi, Anosov/\allowbreak{}Recut \\
Lemma~\ref{lem:csurf} & \lean{Surface.\allowbreak{}cyclicSurface}, \lean{CyclicModel}, \lean{Surface.\allowbreak{}genus\_\allowbreak{}of\_\allowbreak{}cross} & Surface/\allowbreak{}Model, GeoContracts \\
Lemma~\ref{lem:ceig} & \lean{Anosov.\allowbreak{}solW}, \lean{Anosov.\allowbreak{}solL}, \lean{Anosov.\allowbreak{}exists\_\allowbreak{}dual} & Anosov/\allowbreak{}Eigen \\
Theorem~\ref{thm:fwd} & \lean{exists\_\allowbreak{}datum}, \lean{Core.\allowbreak{}forward}, \lean{Roots.\allowbreak{}main\_\allowbreak{}aux}, \lean{multiscale} & Final/\allowbreak{}Assembly, Core/\allowbreak{}Forward, Core/\allowbreak{}Construction, Core/\allowbreak{}Rounding \\
Lemma~\ref{lem:plim} & \lean{Roots.\allowbreak{}L\_\allowbreak{}tend}, \lean{Roots.\allowbreak{}g\_\allowbreak{}surj}, \lean{stable} & Core/\allowbreak{}Construction, Core/\allowbreak{}Rounding \\
Lemma~\ref{lem:pchoose} & \lean{Roots.\allowbreak{}perturb}, \lean{Roots.\allowbreak{}model}, \lean{Roots.\allowbreak{}cand} & Core/\allowbreak{}Construction \\
Lemma~\ref{lem:ss} & \lean{Core.\allowbreak{}offCircle\_\allowbreak{}of\_\allowbreak{}penner}, \lean{Core.\allowbreak{}penner\_\allowbreak{}eigen\_\allowbreak{}eq\_\allowbreak{}one} & Core/\allowbreak{}Converse \\
Theorem~\ref{thm:fathi} & \lean{pennerStretch\_\allowbreak{}of\_\allowbreak{}model}, \lean{PennerStretch}, \lean{NormalForm.\allowbreak{}pennerNormalForm\_\allowbreak{}of}, \lean{Growth.\allowbreak{}modelGrowth}, \lean{modelInvariance\_\allowbreak{}of\_\allowbreak{}le} & Final/\allowbreak{}Assembly, NormalForm/\allowbreak{}Split, Growth/\allowbreak{}Main, StretchBound \\
Remark~\ref{rem:pankau} & \lean{exists\_\allowbreak{}stretchPower}, \lean{Pankau.\allowbreak{}pankau}, \lean{Thurston.\allowbreak{}thurstonGeometry}, \lean{exists\_\allowbreak{}traceField\_\allowbreak{}eq} & Solution, Pankau/\allowbreak{}Main, Thurston/\allowbreak{}Main \\
Definition~\ref{def:saf} & \lean{Fields.\allowbreak{}shapeSAF}, \lean{Fields.\allowbreak{}polyJ} & Defs \\
Lemma~\ref{lem:saf} & \lean{Fields.\allowbreak{}saf\_\allowbreak{}eq\_\allowbreak{}zero} & Fields/\allowbreak{}SAF \\
Lemma~\ref{lem:pf} & \lean{Yazdi.\allowbreak{}pf\_\allowbreak{}bound}, \lean{Yazdi.\allowbreak{}card\_\allowbreak{}bound} & Yazdi/\allowbreak{}Bound, Yazdi/\allowbreak{}Polygon \\
\bottomrule
\end{tabular}
\end{table}
\clearpage

\section*{Statement on the use of AI}

This work was produced autonomously by AI agents running on Grok, in a multi-agent proof search set up by the submitter, who is responsible for its publication. No human mathematical contribution is claimed. Dates below are in US Eastern time.

\emph{Discovery and proof.} On 30 December 2026 one agent found the proof of Theorem~\ref{thm:penner} and of Corollaries~\ref{cor:saf} and~\ref{cor:pf}, together with the result on trace fields, and wrote an informal account, which another agent refereed. Its notes name as tools Penner's construction on a cyclically symmetric surface, with twists composed with a rotation, and Lind's method of a prescribed eigenvector, and its account compares the result with Rafiqi's family~\cite{Ra}. Later the same day a group of four agents explored different approaches to the remaining bi-Perron numbers. One of them, assigned to constructions through fibred cones and Teichm\"uller polynomials, was given the works of McMullen, Hironaka, Rafiqi, and Rafiqi and Zeytin~\cite{Mc00,Hi12,Ra,RZ} as starting points. It surveyed the constructions of Rafiqi and others, set Rafiqi's family aside because each shifted term there raises the constant term by $2$, and then found an informal proof of Theorem~\ref{thm:main}, building on the earlier proof. The cancelling model eigenvector, the descent over scales, the closure in a lattice and the argument for Corollary~\ref{cor:field} come from the earlier proof.

\emph{Formalization.} Also on 30 December 2026, a further agent formalized the algebra of the existence direction of Theorem~\ref{thm:penner} in Lean, and a team of twelve agents then wrote the full formalization \cite{RepoP}. A second team, of ten agents, formalized the proof of Theorem~\ref{thm:main}, reusing supporting code of the first. It replaced the theory of fibred cones used in the informal proof by the direct construction of Sections~\ref{sec:data}--\ref{sec:recut}. In each team a coordinating agent fixed the shared definitions and assembled the final theorems, and the others each proved one part. Further agents made orientation preservation explicit, restated Corollaries~\ref{cor:fried} and~\ref{cor:field} with the notion of realization used in Theorem~\ref{thm:main}, added Corollary~\ref{cor:fried2}, and wrote an account of the proof. On 31 December 2026 other agents packaged both formalizations as standalone repositories.

\emph{Literature search.} AI agents searched the literature on 30 and 31 December 2026 and refreshed the search on 1 January 2027. The search covered arXiv, zbMATH, Crossref, DataCite, Semantic Scholar, OpenCitations, HAL, MathOverflow, Zenodo, Hexagon, Diderot, other preprint servers, the Palomar registry, collections of open problems, more than 200 public repositories of proofs, GitHub, works citing the main sources, and homepages of authors working on the subject. It included other names for the question, such as the surface entropy conjecture. Most bulk scans read only titles and abstracts, and some homepages were unavailable or out of date. The works \cite{BL,Mc03} were consulted as preprints, \cite{Th86} is cited secondhand, and \cite{Tao} is known from its abstract. The search cannot exclude unpublished work.

\emph{Review.} Separate agents checked fidelity to the sources and novelty, and others reviewed the geometric definitions and the statements. For each formalization, five agents independent of those that wrote the proof each examined one of fidelity, vacuity, soundness, generality and style, and all accepted the proof in its original form. A second group of five agents checked Corollary~\ref{cor:fried2} against Fried's wording, confirmed in Lean that the revised statements imply the audited ones, and checked the account of the proof and its citations. Further agents checked the documentation of the repositories. No human expert has reviewed this work.

\emph{Writing.} An agent wrote the account of the proof of Theorem~\ref{thm:main} from the Lean code. Another agent revised it, added the account of Theorem~\ref{thm:penner} and its consequences from the second formalization, and checked the statements against the Lean code.

\end{document}